\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{microtype,amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\usepackage{tikz,pgfplots}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\pgfplotsset{compat=1.18}
\hypersetup{pdftitle={Growth bounds and subexponential enumeration of fixed benzenoids},
  pdfauthor={Kerem Kat},
  pdfkeywords={benzenoids, polyhexes, asymptotic enumeration, exact enumeration},
  pdfsubject={Critical exponents, renewal and enumeration of hole-free polyhexes}}
\definecolor{ink}{HTML}{16324F}
\definecolor{muted}{HTML}{536572}
\definecolor{pale}{HTML}{EFF4F7}
\definecolor{hexblue}{HTML}{C8DCEB}
\definecolor{hexgreen}{HTML}{D8E6CF}
\definecolor{hexamber}{HTML}{F0DDC4}
\definecolor{rulegray}{HTML}{BAC7CF}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Z}{\mathbb Z}

\newcommand{\hexcell}[3][hexblue]{%
  \begin{scope}[shift={({1.5*(#2)},{sqrt(3)*((#3)+(#2)/2)})}]
  \path[draw=ink,line width=0.65pt,fill=#1]
    (0:1)--(60:1)--(120:1)--(180:1)--(240:1)--(300:1)--cycle;
  \end{scope}}
\title{Growth bounds and subexponential enumeration of fixed benzenoids}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID~0009-0005-5871-5185}}
\date{}
\begin{document}
\makeatletter
\let\PaperTitle\@title
\renewcommand{\@title}{\parbox{.80\linewidth}{\centering\PaperTitle}}
\makeatother
\maketitle

\begin{abstract}
Let $B_n$ count connected, hole-free sets of $n$ cells of the
hexagonal tiling up to translation, and let $\kappa$ be their
growth constant. We improve the cumulative bound for
$\sum_{n=1}^N B_n\kappa^{-n}$ from $O(\sqrt N)$ to $O(N^{177/406})$.
We also prove $B_n\kappa^{-n}=O(n^{-216/406}(\log n)^{13/203})$
and $B_{n+1}/B_n=\kappa+O(\sqrt{(\log n)/n})$.
The conjectured asymptotic $B_n\sim A\kappa^n/n$ remains open.
Two walks on a tree of blocks bound the number of possible
joining cells. For exact enumeration we combine adaptive
separators with a signed tree test. The algorithm writes
$B_1,\ldots,B_H$ in binary using $O(\sqrt H)$ working bits and
at most $\exp((C+o(1))\sqrt H)$ bit operations with $C<22$.
On the square lattice we count self-avoiding walks by length and
polygons by length and area through length $L$ in $\exp(O(\sqrt L))$
bit operations and $O(\sqrt L)$ working bits.
\end{abstract}

\begingroup
\setcounter{tocdepth}{1}
\small
\tableofcontents
\endgroup
\clearpage

\section{The counting problem and main results}\label{sec:problem}

The number of fixed benzenoids of area $n$ is conjectured to grow
as $A\kappa^n/n$. Enumeration through area fifty \cite{Jensen}
gives precise numerical estimates of $A$ and $\kappa$. Yet even
the divergence of the sum obtained by dividing each count by
$\kappa^n$ remains open.

We give bounds on the normalized counts and a subexponential
algorithm for computing the counts exactly. Both results turn on
the same question. How many different decompositions can describe
one benzenoid? In Part~I we join smaller benzenoids in many
positions and bound the number of ways to undo the join.
In Part~II we make each configuration determine a unique cut.

\begin{definition}
A \emph{benzenoid} is a finite nonempty set of cells of the regular
hexagonal tiling whose edge-adjacency graph is connected and whose
closed union has no bounded complementary component.  Two benzenoids
are \emph{fixed-equivalent} if one is a translate of the other.
Rotations and reflections are not otherwise identified.
\end{definition}

Write $B_n$ for the number of fixed classes of area $n$, with
unit weight for every class. No matching condition is imposed.
The limit $\kappa=\lim_{n\to\infty} B_n^{1/n}$ exists
\cite{VGJ}, as we recall in Section~\ref{sec:factor}. Put $R=1/\kappa$.

\begin{figure}[h!]
\centering
\begin{tikzpicture}
  \begin{scope}[shift={(0,0)},scale=.36]
    \hexcell{0}{0}
  \end{scope}
  \node[font=\small,align=center] at (0,-1.40) {$n=1$\\one fixed object};
  \begin{scope}[shift={(3.1,0)},scale=.36]
    \hexcell{0}{0}\hexcell{1}{0}
  \end{scope}
  \begin{scope}[shift={(5.9,-.25)},scale=.36]
    \hexcell{0}{0}\hexcell{0}{1}
  \end{scope}
  \begin{scope}[shift={(8.6,.15)},scale=.36]
    \hexcell{0}{0}\hexcell{1}{-1}
  \end{scope}
  \node[font=\small,align=center] at (6,-1.40)
    {$n=2$\\three orientations, $B_2=3$};
  \begin{scope}[shift={(12,0)},scale=.29]
    \foreach \x/\y in {1/0,0/1,-1/1,-1/0,0/-1,1/-1}
      {\hexcell[hexamber]{\x}{\y}}
  \end{scope}
  \node[font=\small,align=center] at (12,-1.40) {excluded\\six-cell ring};
\end{tikzpicture}
\caption{What is counted.  A rotation is a different fixed object only when
it is not already a translation of the original.  The six-cell ring is
excluded because its central cell is missing.}
\label{fig:objects}
\end{figure}

\begin{conjecture}[Target asymptotic]
\label{conj:target}
There is a constant $A\in(0,\infty)$ such that
\begin{equation}
 B_n\sim A\frac{\kappa^n}{n},
 \qquad\text{equivalently}\qquad nB_nR^n\longrightarrow A.
 \label{eq:target}
\end{equation}
\end{conjecture}

Jensen \cite{Jensen} estimates $\kappa\simeq5.161930154$ and
$A\simeq0.2808499$. The conjecture predicts cumulative mass
$A\log N$ to first order. An upper bound for the sum need not
exclude high isolated peaks. Conversely, adding pointwise upper
bounds can overestimate how often large values occur.

\paragraph{Notation.}
We take one representative per translation class and fix one of
the three lattice directions for rows. All logarithms are natural
unless a base is indicated. We use $f\ll g$ to mean $f=O(g)$.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
$u_0=1$, $u_n=B_nR^n$ for $n\ge1$ & normalized counts with the empty shape adjoined\\
$V_N=\sum_{n=0}^N u_n$ & cumulative mass through area $N$\\
$t(P)$, $T_n=\sum_{|P|=n}t(P)$ & occupied rows of $P$ and their total at area $n$\\
$v_n=T_nR^n$, $a_n=T_n/B_n$ & normalized row total and mean row span\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Growth by area}
V\"oge, Guttmann and Jensen \cite[pp.~458--459]{VGJ} prove
existence of $\kappa$ and sketch how to adapt Madras's joining method
\cite{Madras} to obtain the pointwise bound
\[
 B_n\le \frac{9\kappa^{n+1}}{2\sqrt{2n}}.
\]
Summing gives $V_N=O(\sqrt N)$. We compare the powers in these
bounds with Theorem~\ref{thm:cubic-abel} and the conjecture.
The table omits the logarithmic factor in the bound for $u_n$.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Exponent & Bound from \cite{VGJ} & This paper & Conjectured\\
\midrule
Power of $N$ in $V_N$ & $0.500$ & $177/406\simeq 0.436$ & $0$ (logarithmic)\\
Power of $n$ in $u_n$ & $-0.500$ & $-216/406\simeq -0.532$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}

We count joins between \emph{unequal} areas. The extra choices make
the joining cell harder to identify. Controlling this ambiguity is
the main work of Part~I.

\begingroup
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{\Alph{theorem}}
\renewcommand{\theHtheorem}{main.\Alph{theorem}}
\begin{theorem}[Cumulative and pointwise bounds]\label{thm:cubic-abel}
Uniformly for positive integers $N,n$,
\[
 V_N\ll N^{177/406},\qquad
 \sqrt n\,B_nR^n\le v_n
 \ll n^{-13/406}(\log(2n))^{13/203}.
\]
In particular $B_nR^n\ll n^{-1/2-13/406}(\log(2n))^{13/203}$.
\end{theorem}

\paragraph{The ratio limit.}
As V\"oge, Guttmann and Jensen \cite[p.~458, equation~(7)]{VGJ}
point out, the existence of $\kappa$ leaves open whether
$B_{n+1}/B_n$ tends to $\kappa$. We prove convergence with a
rate.

The proof of Theorem~\ref{thm:ratio-rate} bypasses the Abel estimate.
Independent changes of boundary cells limit how fast the slope of
$\log B_n$ can fall. A cut at a prescribed scale then bounds the
slope from both sides. For this proof one can go from the block
tree in Section~\ref{sec:blocks} directly to
Sections~\ref{sec:boundary-changes} and~\ref{sec:ratio-rate}.

\begin{theorem}[Uniform comparison of nearby areas]\label{thm:ratio-rate}
For $W_n=B_n$ or $W_n=T_n$,
\[
 \log\frac{W_{n+1}}{\kappa W_n}
   =O\left(\sqrt{\frac{\log n}{n}}\right).
\]
For every sequence $r_n\ge0$ with $r_n=o(\sqrt{n/\log n})$,
\[
 \sup_{j\in\Z,\,|j|\le r_n}
 \left|\frac{u_{n-j}}{u_n}-1\right|\longrightarrow0 .
\]
\end{theorem}

In particular $B_{n+1}/B_n=\kappa+O(\sqrt{(\log n)/n})$.
Even the accumulated error over $o(\sqrt{n/\log n})$ consecutive
ratios tends to zero after normalization.
For self-avoiding walks on $\Z^d$, $d\ge2$, Kesten
\cite[Theorem~1 and (1.6)]{Kesten} used a pattern theorem to
show that $c_{n+2}/c_n\to\mu^2$, where $c_n$ counts walks
from the origin and $\mu$ is their growth constant.
Madras \cite[Theorem~2.2]{MadrasPatterns} derived a ratio limit
for lattice clusters from a pattern theorem and additional growth
and replacement hypotheses. Van der Hofstad and Kager
\cite[preprint, Corollary~1.10]{HK} used pattern counts to obtain a ratio
limit for cluster probabilities in random fields.
The strengthened ratio theorem of Madras and Peters
\cite[Theorem~6]{MP} assumes, in particular, two common patterns
with a precise replacement property. The pattern theorem in
\cite[Theorem~4]{MP} does not establish this hypothesis for the
hole-free subclass. Here Lemma~\ref{lem:removal-entropy}
supplies many removable cells outside an exponentially small
exceptional set. Independent replacements then bound the second
difference of the logarithm. To obtain the rate we also need the
prescribed-scale split of Lemma~\ref{lem:scale-split}.

\paragraph{Mass on each scale.}
Splitting a large shape into two
pieces of comparable area forces some normalized mass to occur
on every sufficiently large scale.

\begin{theorem}[Proportional area windows]\label{thm:explicit-window}
Put $\zeta=203/255$. For every $\eta>\zeta$ there is
$c=c_\eta\in(0,1/2)$ such that, for all sufficiently large $n,N$,
\begin{align}
 B_n&\ll_\eta n^\eta
   \sum_{cn\le k\le n/2} B_kB_{n-k},\label{eq:window-convolution}\\
 \sum_{cN\le k\le N} B_kR^k&\gg_\eta N^{-\eta}.
 \label{eq:window-mass}
\end{align}
Consequently,
\[
 \sum_{1\le k\le N} k^\eta B_kR^k\gg_\eta\log N .
\]
\end{theorem}

This lower bound and Theorem~\ref{thm:cubic-abel} constrain even the
logarithmic rate of decay.
If $u_n=n^{-\theta+o(1)}$, the mass on $[cN,N]$ for fixed
$0<c<1$ is $N^{1-\theta+o(1)}$, by bounding each term between
$n^{-\theta-\epsilon}$ and $n^{-\theta+\epsilon}$ for large $n$.
The cumulative bound in Theorem~\ref{thm:cubic-abel} gives $1-\theta\le177/406$.
Combining this with Theorem~\ref{thm:explicit-window} as $\eta\downarrow203/255$ gives
\begin{equation}\label{eq:theta-range}
 B_n=\kappa^n n^{-\theta+o(1)}
 \quad\Longrightarrow\quad
 \frac{229}{406}\le\theta\le\frac{458}{255}.
\end{equation}
The three theorems themselves assume no power law. In particular,
the proportional-window lower bound tends to zero. It does not
establish divergence of the normalized sum.

\subsection{Exact enumeration}
One way to count each shape once is to let its occupied cells
determine a separator. Although we do not know those cells in advance,
we can certify the separator by counts in a small number of rectangles.
The challenge is to combine the two sides without storing all
possible connections between them.

\begin{theorem}[Exact enumeration in square-root space]
\label{thm:signed-stream}
There is a deterministic algorithm emitting $B_1,\ldots,B_H$ in binary
using $O(\sqrt H)$ working bits and at most
\[
  \exp\bigl((C+o(1))\sqrt H\bigr)
  \quad\text{bit operations},\qquad
  C=\frac74\sqrt{\frac{8\cdot58}{9\log(7/5)}}<22 .
\]
The output stream is write-only. No external tables are required.
Logarithms in the constant are natural.
\end{theorem}
\endgroup

\paragraph{Comparison of size parameters.}
Theorem~\ref{thm:signed-stream} is an asymptotic complexity
bound. Its leading constant and unspecified lower-order terms
give no practical crossover estimate. The transfer method in \cite{Jensen} uses pruning to extend
the table of fixed counts through area fifty.
Zbarsky \cite[Sections~2 and~4]{Zbarsky} counts self-avoiding
walks and polygons of length $p$ on the square lattice in
$\exp(O(\sqrt{p\log p}))$ time. Theorem~\ref{thm:square-grid}
removes the logarithm under the square root in this bound and
also records polygon area. The choice of size parameter matters
for transferring such a result to benzenoids. A connected $h$-cell set has
at least $h-1$ internal adjacencies, so its perimeter is at
most $4h+2$. In a sparse sweep the possible positions of the
crossings contribute a binomial factor. Our cuts adapt to the
occupied mass so that the logarithms of these factors can be
summed along a recursion path at cost $O(\sqrt H)$.

Cai and Maran \cite[Theorems~3 and~5]{CM} give
$\exp(O(\sqrt M))$ time for cycle counting in certain cubic
planar hosts on $M$ vertices. Their extension also discusses
counting enclosed faces. An enclosing lattice box for all shapes
through area $H$ can have order $H^2$ sites. Thus a square-root
bound in host size alone does not give the area bound here.
Nederlof's planar pattern theorem \cite[Theorem~1.1]{Nederlof}
has a square-root exponent in pattern size up to polylogarithmic
factors, with additional dependence on the separations of the pattern.

Theorem~\ref{thm:perimeter-stream} also counts by perimeter
and area together. A perimeter cutoff $L=O(\sqrt H)$ leads to
$\exp(O(H^{1/4}))$ bit operations for that sector.

\subsection{How the bounds arise}
\paragraph{Counting inverse images.}
For a pair of shapes, shifting one across the rows of the other
gives many ways to connect them by one additional cell.
The resulting shape may have several cells that could have served
as the connector. When both pieces exceed a third of the area,
these candidates lie on a single path in the tree of blocks.
Two walks started from opposite ends of the path assign probabilities
to the possible cuts. An Abel integral controls the joint cost of
locating the same cut. We use this cost twice, first on a
diameter for an upper bound and then on a path selected by
the masses of its two ends for the lower bound.

Hammond \cite[Theorem~1.3 and Section~4]{Hammond} controls
multiplicity of polygon joins through global join plaquettes.
His result concerns square-lattice polygons counted by perimeter
on a density-one set of even lengths. Here a bound on the
diameter of the fragment between two potential cuts gives an
estimate on short intervals of areas. Combining this with
boundary changes yields a bound at every area.

Section~\ref{sec:diameter} bounds the cost of predicting a cut in
terms of a parameter $\gamma$. Appendix~\ref{app:cubic-checks}
verifies the required inequalities for $\gamma=26/203$.
Section~\ref{sec:short-intervals} combines the resulting diameter
estimate with boundary changes to prove Theorem~\ref{thm:cubic-abel}.
Section~\ref{sec:proportional-windows} uses the same prediction estimate
on paths with substantial mass at both ends to prove
Theorem~\ref{thm:explicit-window}.

The following powers all come from that one prediction estimate.
The diameter and pointwise rows omit logarithmic factors. In the
last row the window estimate requires $\eta$ strictly above $\zeta$.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & Dependence on $\gamma$ & At $\gamma=26/203$\\
\midrule
Power of $N$ in the bound for $V_N$ & $\beta_\gamma=(1-\gamma)/2$ & $177/406$\\
Diameter scale & $D=1-\gamma/2$ & $190/203$\\
Saving beyond $n^{-1/2}$ for $u_n$ & $\gamma/4$ & $13/406$\\
Proportional-window threshold & $\zeta=1/(1+2\gamma)$ & $203/255$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Certifying a cut.}
Part~II can be read independently of the growth estimates.
Section~\ref{sec:adaptive-frame-algorithm} shows how to select
one frame per configuration and bound its cost. Section~\ref{sec:local-sums}
proves a counting theorem for local weights. It applies directly
to walks and polygons in Section~\ref{sec:perimeter-enumeration}.
For enumeration by the number of hexagons, in
Section~\ref{sec:signed-stream} a local rule reduces connectivity
and the absence of holes to a single tree test. A determinant
then allows us to evaluate just one coefficient at a time.
Recomputing these coefficients keeps the working space small
even when the output integers themselves have order $H$ bits.

\section{Geometry, factorization and joining}\label{sec:factor}
We use two ways of joining benzenoids. An extremal join gives an
ordered factorization and a bound for the mass in every area interval.
A second join allows many relative placements. It adds one cell whose
location determines the inputs and the placement.

\subsection{Single-edge joins and directional cuts}
Write the cell centres in axial coordinates $(x,y)\in\Z^2$.
The neighbour increments in cyclic order are
\begin{equation}\label{eq:neighbors}
 E=(1,0),\enspace NE=(0,1),\enspace NW=(-1,1),\enspace
 W=(-1,0),\enspace SW=(0,-1),\enspace SE=(1,-1).
\end{equation}
Columns have fixed $x$, rows fixed $y$. Connectivity makes each
coordinate projection an integer interval. Write $t(P)$ for the
number of occupied rows and $p(P)$ for the perimeter in cell edges.
Two cells meeting at a vertex also share an edge. At a boundary
vertex one or two of the three incident cells are occupied, so
the boundary has degree two there. Connectivity and absence of holes
give a single simple boundary cycle and a closed disk.

Use the extremal join of V\"oge, Guttmann and Jensen
\cite[Theorem~1]{VGJ}. Translate $Q$ so that its leftmost column
immediately follows the rightmost column of $P$. Match the lowest
cell in this column of $Q$ to the height of the highest cell in
the last column of $P$. Denote the union by $P\star Q$.

\begin{lemma}[Single-edge joining]
\label{lem:join}
Exactly one cell edge joins $P$ and the translated $Q$.  Their union is
a benzenoid, and
\begin{equation}
 |P\star Q|=|P|+|Q|,\qquad
 p(P\star Q)=p(P)+p(Q)-2.
 \label{eq:additivity}
\end{equation}
\end{lemma}
\begin{proof}
Let $a$ be the common extreme height.  Cross-column neighbours join a
left cell at height $y$ to a right cell at $y$ or $y-1$.  All relevant
left heights are at most $a$, and all relevant right heights are at
least $a$. Hence just the two cells at height $a$ meet. The closed
disks intersect along the single shared edge, so their union is a
disk. Counting cells and exposed edges gives \eqref{eq:additivity}.
\end{proof}

\begin{definition}
An interface between occupied columns $k$ and $k+1$ is a
\emph{cut} if
\begin{equation}
 \max\{y:(k,y)\in P\}=\min\{y:(k+1,y)\in P\}.
 \label{eq:cut}
\end{equation}
A benzenoid with no such cut is \emph{indecomposable} for this particular
operation. A bridge of the cell graph need not give a cut, as a vertical
two-cell column illustrates.
\end{definition}

\begin{lemma}[Unique factorization]
\label{lem:factor}
Every benzenoid has a unique expression as an ordered $\star$-product
of indecomposable benzenoids, up to translating the factors.
\end{lemma}
\begin{proof}
At a cut, the argument of Lemma~\ref{lem:join} gives exactly one
crossing adjacency. Each side is connected, since every component
must meet that adjacency. A hole of the left side could only contain
vacant cells with $x\le k$, as cells with $x>k$ escape directly east.
Such a hole would remain vacant and bounded in $P$. The right side
is hole-free by the same argument.

Removing whole columns outside a retained interface leaves its two
extrema unchanged. Cutting at every interface satisfying \eqref{eq:cut}
therefore gives indecomposable pieces. Conversely each join creates
one cut and preserves all internal cut conditions. Thus the product
recovers its factors in order. The height matching fixes every
relative translation, independently of parenthesization.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{scope}[scale=.62]
\foreach \x/\y in {0/0,0/1,1/0}{\hexcell[hexblue]{\x}{\y}}
\foreach \x/\y in {2/0,2/1}{\hexcell[hexgreen]{\x}{\y}}
\foreach \x/\y in {3/1,4/0,4/1}{\hexcell[hexamber]{\x}{\y}}
\draw[ink,line width=2pt] (2,{sqrt(3)})--(2.5,{sqrt(3)/2});
\draw[ink,line width=2pt] (3.5,{2.5*sqrt(3)})--(4,{2*sqrt(3)});
\end{scope}
\node[align=left,font=\small,text width=6.9cm,anchor=west] at (5.2,1.75)
  {Three indecomposable factors of areas $3,2,3$.\\[.5em]
   Thick edges are the two joins.\\[.5em]
   $h=3+2+3=8$,\\
   $p=12+10+12-2-2=30$.\\[.5em]
   The two three-cell factors each have a triangle in their cell-adjacency graph.};
\end{tikzpicture}
\caption{A product with two cuts. The colours distinguish the three
factors. At each thick edge the maximum height in the column on the
left equals the minimum height in the next column.}
\label{fig:join}
\end{figure}

\subsection{The growth constant}
We need finiteness of the growth rate and a lower bound strong
enough to make the exceptional shapes in Lemma~\ref{lem:removal-entropy}
exponentially rare. Both estimates have short proofs.

\begin{lemma}[Rooted cluster estimate]\label{lem:rooted-estimate}
At $z=4/27$,
\[
 \sum_{h\ge1}hB_hz^h\le\frac{27}{16}.
\]
\end{lemma}
\begin{proof}
Occupy cells independently with probability $1/3$. A connected set of
$h$ cells has at most $2h+4$ distinct exterior neighbours. Indeed, the
union of its cells and their neighbours starts with seven cells and
grows by at most three per addition in connected order, since adjacent
cells and their two common neighbours already belong to the union.
Thus each prescribed cluster containing the origin occurs with
probability at least
\[
 (1/3)^h(2/3)^{2h+4}=(16/81)z^h .
\]
Each translation class gives precisely $h$ such placements, since a
finite nonempty set has no nonzero translational period. These events
are disjoint over all placements and sizes and require an occupied
origin. Summing up to any finite size and letting it increase proves
the inequality.
\end{proof}

\begin{proposition}[Growth bounds]\label{prop:growth}
For $m,n\ge1$ we have $B_{m+n}\ge B_mB_n$, and
\[
 7/2<\kappa=\lim_{h\to\infty} B_h^{1/h}
       =\sup_{h\ge1} B_h^{1/h}\le27/4 .
\]
\end{proposition}
\begin{proof}
In $P\star Q$ the joining cut is the unique column interface with
exactly $m=|P|$ cells on the left. This proves injectivity for fixed
areas. Fekete's lemma applied to $\log B_h$ gives the limit and
supremum formula. Lemma~\ref{lem:rooted-estimate} gives the upper bound.

For the lower bound take successive columns consisting of intervals of
one, two or three cells. Relative to the bottom of a column of height
$k$, the next column of height $\ell$ can start anywhere from $-\ell$
to $k-1$. These $k+\ell$ choices give adjacency, and a missing cell
escapes vertically in its column. The normalized shape recovers every
height and offset. At area weight $x$, the transition matrix is
$M_{k\ell}(x)=(k+\ell)x^\ell$. For $w_k=2k+3$,
\[
 343\bigl(M(2/7)w-w\bigr)=(141,213,285)^{\mathsf T}>0.
\]
Thus $M(x)w\ge w$ still holds for some $0<x<2/7$. Fix the first
column to be a singleton. For every $m\ge0$ the total weight of the
resulting shapes with $m+1$ columns is at least
$x(M(x)^m w)_1/9\ge5x/9$. Summing over widths proves $R\le x<2/7$.
\end{proof}

\subsection{Renewal and interval mass}\label{sec:renewal}
To compare intervals of different areas, we expose the factors one at
a time. Write $G(z)=\sum_{n\ge1}B_n z^n$ and $U(s)=1+G(Rs)$.
Let $i_h$ count indecomposable fixed benzenoids and put
$I(z)=\sum_{h\ge1}i_hz^h$. A vertical column has no cut, so
$i_h\ge1$ for every $h$. With the empty word contributing the
constant term, Lemma~\ref{lem:factor} gives
\begin{equation}\label{eq:sequence}
 G(z)=\frac{I(z)}{1-I(z)},\qquad
 i_n=B_n-\sum_{j=1}^{n-1}i_jB_{n-j}.
\end{equation}
For $0\le x<R$ we have $I(x)=G(x)/(1+G(x))<1$. Monotone convergence
therefore gives
\begin{equation}\label{eq:critical-mass}
 I(R)=\sum_{h\ge1}i_hR^h\le1,\qquad
 I(R)=1\ \Longleftrightarrow\ G(R)=\infty .
\end{equation}
We will use the renewal identity in both cases. Put
\begin{equation}\label{eq:normalized}
 q_j=i_jR^j,\qquad Q(s)=I(Rs),\qquad u_0=1 .
\end{equation}
By \eqref{eq:sequence},
\begin{equation}\label{eq:renewal}
 U(s)=\frac{1}{1-Q(s)},\qquad
 u_h=\sum_{j=1}^h q_j u_{h-j}\quad(h\ge1).
\end{equation}
Start at zero and at each step independently advance by $j\ge1$
with probability $q_j$, stopping with probability $1-Q(1)$.
By conditioning on the first step, $u_h$ is the probability of
visiting $h$. For all integers $a\ge0$, $m\ge1$ this gives
\begin{equation}\label{eq:restart}
 \sum_{a<h\le a+m}u_h\le V_{m-1},\qquad V_{2m+1}\le2V_m .
\end{equation}
Indeed, conditional on the first visit to $(a,a+m]$, the remaining
distance to its right endpoint is at most $m-1$. Restarting there
bounds the expected number of visits, including the first, by
$\sum_{j=0}^{m-1}u_j$. Applying this to $(m,2m+1]$ gives the
second assertion.

\subsection{A one-cell join at each row offset}\label{sec:join}
We give the construction sketched by V\"oge, Guttmann and Jensen
\cite[Theorem~3, p.~459]{VGJ} following Madras \cite{Madras}.
The counts below use every offset in a fixed direction and allow
unequal input areas.

Call $P,Q$ \emph{forward separated} if no cell of $P$ is adjacent
to any cell of $Q+jE$ for any integer $j\ge0$. This excludes overlaps
as well, since one further shift would produce an adjacency.
\begin{lemma}[Safe connector]\label{lem:connector}
Let $P,Q$ be forward-separated benzenoids with at least one common
neighbouring cell. There is an empty common neighbour $c$ such that
$P\cup Q\cup\{c\}$ is a benzenoid of area $|P|+|Q|+1$.
\end{lemma}
\begin{proof}
Choose a common neighbour $c$ maximal in lexicographic order $(y,x)$.
It is empty, since otherwise there would be cross adjacency.
The connector is good when its neighbours in each input form one
nonempty cyclic arc. A good connector meets each of the two disjoint
cell unions in one connected proper boundary arc.
Euler inclusion--exclusion gives characteristic $1+1+1-1-1=1$.
The union is connected and therefore hole-free.

If a connector is bad, at least three occupied arcs occur on its six
neighbour positions. Different input labels cannot be adjacent.
Distinct arcs of the same input are separated by a vacant position.
Thus exactly three alternating singleton positions are occupied, with
both labels present. Of the twelve possible labelled alternating patterns,
forward separation allows only the following six. In each excluded pattern
a $Q$-cell moves adjacent to a $P$-cell after a nonnegative $E$ shift.
To check the list, use either $\{NE,W,SE\}$ or $\{E,NW,SW\}$
and assign a nonempty proper subset to $P$. For every pair $p,q$
of opposite labels, discard the assignment if $p-q+v$ is a
nonnegative multiple of $E$ for any neighbour increment $v$.
All positions in the table are relative to $c$.
\[
\begin{array}{c|c|c}
 P\text{ neighbours}&Q\text{ neighbours}&
 \text{larger common neighbour}\\ \hline
 NE,W&SE&E\\
 W,SE&NE&NW\\
 W&NE,SE&NW\\
 NW,SW&E&NE\\
 NW&E,SW&NE\\
 SW&E,NW&\text{exception}
\end{array}
\]
The third column contradicts maximality in the first five cases.
In the last case (Figure~\ref{fig:exception}) take $c'=c+W$, a common neighbour of $c+SW$ in $P$
and $c+NW$ in $Q$. If $c'$ were bad, its occupied $SE$ and $NE$
positions force its third alternating position $W$ to be occupied.
If that cell belongs to $P$, the cell $c+(-2,1)$ is a common neighbour
above $c$. If it belongs to $Q$, translating it once by $E$ makes it
adjacent to the $P$-cell $c+SW$. Both possibilities contradict the
hypotheses. Therefore $c'$ is good.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.51]
 \hexcell[hexblue]{0}{-1}
 \hexcell[hexgreen]{-1}{1}
 \hexcell[hexgreen]{1}{0}
 \hexcell[white]{0}{0}
 \hexcell[hexamber]{-1}{0}
 \hexcell[white]{-2}{0}
 \node at (0,0) {$c$};
 \node at (-1.5,-.866) {$c'$};
 \node at (-3,-1.732) {$?$};
 \node at (0,-1.732) {$P$};
 \node at (-1.5,.866) {$Q$};
 \node at (1.5,.866) {$Q$};
\end{tikzpicture}
\caption{The exceptional row of the connector table. The two $Q$ contacts
at $c$ are separated. Moving west to $c'$ gives a contact with
each input. For $c'$ to be bad, the site marked $?$ would have to
be occupied. Both possible labels lead to contradictions.}
\label{fig:exception}
\end{figure}

\begin{theorem}[Joining and recovery at a marked connector]\label{thm:bound}
Translate each input so that both coordinate minima are zero.
For each ordered pair $P,Q$ and integer $-t(Q)\le\ell\le t(P)$
there is a deterministic join $X_\ell$ of area $|P|+|Q|+1$
at row offset $\ell$. Its translation class with the connector
marked recovers $P,Q$ in order and $\ell$. Moreover
\begin{equation}\label{eq:offset-span}
 \sum_{\ell=-t(Q)}^{t(P)}t(X_\ell)\ge3t(P)t(Q).
\end{equation}
If $|P|=|Q|$, the unmarked output suffices for recovery.
\end{theorem}
\begin{proof}
Put $a=t(P)$ and $b=t(Q)$. The row intervals $[0,a-1]$ and
$[\ell,\ell+b-1]$ have distance at most one. Hence there exists
an integer $j$ for which $Q+(j,\ell)$ has an edge contact with $P$.
Choose the largest such $j$. At this contact the increment from
the $P$ endpoint to the translated $Q$ endpoint is $E$, $NE$ or
$SE$. Each of $NW,SW$ allows a further shift by $E$ and $W$
allows a shift by $2E$.

Now put $Q'=Q+(j+1,\ell)$. The two inputs are forward separated.
The former contact endpoints are now at distance two, with the
old position of the moving endpoint a common neighbour. Apply
Lemma~\ref{lem:connector}, with the deterministic choice in its
proof, to obtain $X_\ell$. Deleting the marked cell recovers
the two components. Their order is forced since $P+E$ is adjacent
to $Q'$, ruling out the reversed order by forward separation.
The difference of their minimum row coordinates recovers $\ell$.

The output contains both row intervals. With $x_+=\max(x,0)$,
\begin{align*}
 \sum_{\ell=-b}^a t(X_\ell)
 &\ge\sum_{\ell=-b}^a [a+(\ell+b-a)_++(-\ell)_+]\\
 &=a(a+b+1)+b(b+1)\ge3ab .
\end{align*}
Each positive part contributes $1+\cdots+b$.

For equal areas, deleting any other cell leaves the connector
and the entire opposite input in a component of size at least $h+1$.
Thus the connector is the unique cell whose deletion leaves two
components of size $h$.
\end{proof}

\begin{proposition}[Mean span at fixed area]\label{prop:span}
For every $h\ge1$,
\[
 \sqrt h\,u_h\le v_h\le\frac{\kappa}{3}.
\]
\end{proposition}
\begin{proof}
For column and row spans $W_x,W_y$ the bounding rectangle gives
$W_xW_y\ge h$. By coordinate symmetry the mean row span is
$a_h=\E[(W_x+W_y)/2]\ge\sqrt h$, proving the first bound.
For the second, sum \eqref{eq:offset-span} over all ordered pairs
of area $h$. Unmarked injectivity gives $T_{2h+1}\ge3T_h^2$,
hence $v_{2h+1}\ge3R v_h^2$.
Also $v_m\le m$ since $t(P)\le m$ at area $m$ and $B_mR^m\le1$.
For $m=2^j(h+1)-1$, iteration gives
$(3R v_h)^{2^j}\le3R v_m\le3Rm$. Taking $2^j$-th roots and
letting $j\to\infty$ yields $v_h\le1/(3R)$.
\end{proof}

\clearpage
\part{Growth by area}\label{part:growth}

\section{Counting joins by cuts on a diameter}
\label{sec:diameter}
Theorem~\ref{thm:bound} gives many placements for each pair of
inputs. How many times have we counted the same output?

\paragraph{A chain with three possible connectors.}
Consider a horizontal chain of thirteen cells. Require both inputs
to have more than a third of the output area. Removing the sixth,
seventh or eighth cell from the left gives respectively
$(5,7)$, $(6,6)$ or $(7,5)$ cells in the two chains. Each pair
recreates the same chain at row offset zero. Knowing that the
inputs have equal area singles out the seventh cell. If all three
area pairs are allowed, the output alone cannot tell us which
join was used.

When both inputs exceed a third of the output area, all possible
connectors lie on a single path in a tree. A long path allows many
connectors, but it also gives us many ways to cut the output back
into pieces. We exploit this second count to bound the first.

The cuts used for recovery differ from the original join. At each
interior cell of a longest path we make two pieces sharing that cell.
Two independent walks, one in each piece, try to locate the shared
cell. We will bound their joint cost along the path
(Proposition~\ref{prop:joint-cuts}). This controls a moment of the
diameter, from which we deduce a bound on the cumulative mass
(Theorem~\ref{thm:aggregate-power}) and a tail estimate for the
diameter itself (Corollary~\ref{cor:diameter}).

\subsection{Blocks and balanced connectors}\label{sec:blocks}
A block of the cell graph is a maximal two-connected subgraph
or a bridge with its two endpoints. Use the incidence tree with
one node for each cell and one for each block, joined by membership.
Indeed distinct blocks share at most one vertex, and a cycle of
incidences would combine its blocks into a larger two-connected
subgraph. Connectivity follows from that of the cell graph.
The distance between two cells will count the block nodes on
their path, half the ordinary tree distance. Denote the largest
such distance by $\Delta(X)$, zero for a singleton.
In particular $\Delta(X)\le |X|-1$.

\begin{lemma}\label{lem:chain}
In a shape of area $n$, cells whose deletion leaves two components
each of size strictly greater than $n/3$ lie on a single path
in the incidence tree. There are at most $2(1+\Delta)$ choices
of such a cell and an ordering of its two shores.
\end{lemma}
\begin{proof}
Each candidate has degree two in the tree since the branches
at a cell correspond exactly to the components after deletion.
If the minimal subtree containing the candidates branches, take
three of its leaves. Beyond each leaf, away from the subtree,
lies a component with more than $n/3$ cells. These three components
are disjoint, which is impossible. A path between cells contains
at most $1+\Delta$ cell nodes.
\end{proof}

\subsection{Recovering a split from its two pieces}
In the thirteen-cell chain, removing the seventh cell gave two
chains of six. For the recovery argument we keep that cell in
\emph{both} pieces, giving two chains of seven. Identifying their
shared cell recovers all thirteen cells. Figure~\ref{fig:diameter-split}
shows how this operation treats side branches.

Choose distinct cells $x,y$ of a shape $X$. For each internal
cell $z$ on their incidence path,
delete the incidence edge from $z$ to the next block towards $y$.
The piece $P$ on the $x$ side retains $z$ and all its side
branches. Give the other piece $Q$ a copy of $z$ as a leaf
incident to that next block. The two trees consist of whole
blocks with the indicated incidences. Distances between cells
within either piece are unchanged. Writing $\delta_X(x,y)$ for the
distance between the endpoints, we have
\[
 |P|+|Q|=|X|+1,\qquad
 \delta_X(x,y)=\delta_P(x,z)+\delta_Q(z,y)\le\Delta(P)+\Delta(Q).
\]
There are no adjacencies between the exclusive parts.
In the hexagonal tiling any two cells that meet at a vertex
also share an edge. Thus the closed pieces intersect in exactly
one hexagon. Euler additivity gives $\chi(P)+\chi(Q)=2$,
so both connected pieces are hole-free.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{output/figures/diameter_split.png}
\caption{A diameter in a ten-cell incidence tree. Circles denote cells
and squares denote blocks. The two walks end at the same cell $z$.
The branch through $u$ stays in $P$, so the interval at $z$ has
length three in the original tree but contributes only one cell to
$Q$. The bar counts cells by nearest diameter node, omitting blocks
of zero mass. This example illustrates the split convention used in
Proposition~\ref{prop:joint-cuts}.}
\label{fig:diameter-split}
\end{figure}

For recovery we will choose a diameter of $X$, taking the
lexicographically first possible $x$ and then the first
possible $y$ in axial coordinates. This choice is invariant
under translation. Now $\delta_X(x,y)=\Delta(X)$.
Given $P$, there are at most two possibilities for its starting
cell $x$, without knowing $z$. In fact $x$ is the first farthest
cell from $z$ in $P$. A greater distance would extend the
diameter through $z$ to $y$, and an earlier tie would contradict
the choice of $x$. Likewise $y$ is the first farthest from $z$ in
$Q$. To list all possible first farthest cells in a tree, take
the midpoint $o$ of any diameter. Projection onto that diameter
shows that every cell is within half its length of $o$.
The cells attaining that radius occur in at least two components
of the tree minus $o$. From $z\ne o$ the farthest cells are
precisely the radius cells outside the component containing $z$.
Thus list the first radius cell and the first one outside its
component. The first choice also works for $z=o$.

\subsection{Predicting the same cut from both ends}
For a fixed ordered pair $P,Q$, specifying the two copies of $z$
determines the relative translation and hence the union. Given
starting cells $x,y$ this also identifies the split on the path
between them. Sample a cell in each piece independently and identify
the two returned cells. The events corresponding to distinct splits
are disjoint, so their probabilities sum to at most one.

How should we sample? Index the internal cells of a fixed path from
$x$ to $y$ by $i$. For split $i$, let $p_i,p'_i$ be the probabilities
of returning its shared cell from the two pieces, starting at $x,y$
respectively. Uniform sampling gives only $1/(|P|\,|Q|)$ for their
product. Our goal is a rule for which
\[
                 \sum_i (p_i p'_i)^{-\gamma}\ll |X|
\]
for some $\gamma>0$. On a path with many cuts this forces a large
total recovery weight by Jensen's inequality. We will need this
estimate even for paths shorter than a diameter.

In each rooted tree the walk chooses a child or stops at a cell.
A large continuation should be favoured over small side branches.
If $t$ is the ratio of the continuation mass to the total competing
mass, we require continuation probability at least $\phi(t)$. At successive choices
the inverse probabilities raised to $\gamma$ multiply. Bound each
factor by $1+K(t)=\phi(t)^{-\gamma}$ and expand the product.
The masses along the path
will form an interval partition. Each gap between selected intervals
can be charged to its two neighbours if $K$ admits a suitable
positive integral representation. The resulting bound absorbs two
charges per interval, each with a factor $\int K$. This explains
the threshold $1/2$ below.

\paragraph{The profile.}
Two costs enter the proof. Moving the target within an interval
of length $b\ge2$ costs at most $b^{7\gamma/2}$, and stopping at
the target costs at most $2^\gamma b^{8\gamma/5}$. We want their
product to be at most $b$. Bounding $2^\gamma$ by $b^\gamma$
gives the restriction $(1+8/5+7/2)\gamma<1$.
We therefore fix $0<\gamma<10/61$. Suppose $\phi:(0,\infty)\to(0,1)$ is
increasing and continuously differentiable, with
$\phi(t)+\phi(1/t)=1$. Set
\[
 S(t)=\frac{t\phi'(t)}{\phi(t)},\qquad
 K(t)=\phi(t)^{-\gamma}-1,\qquad
 w(t)=\sqrt t(t+\sigma),\quad \sigma=1/4 .
\]
We require the slope bounds
\begin{equation}\label{eq:walk-derivatives}
 \frac1{1+t}\le S(t)\le\frac85\quad(0<t\le1),\qquad
 S(t)\le\frac{7}{2(1+t)}\quad(t>0).
\end{equation}
Here $\sigma=1/4$ puts each interpolation point at the midpoint
of a half-interval. This will let us bound two point values by
integrating over disjoint halves. We also assume that $K$ is
log-convex and satisfies the Abel condition
\begin{equation}\label{eq:walk-abel}
 \lambda=\int_0^\infty K(t)\,dt<\tfrac12,\qquad
 \Psi(s)=w(1/s)K(1/s)
 =\int_{r>s}\frac{\mu(dr)}{\sqrt{r-s}}\quad(s>0)
\end{equation}
for a nonnegative Borel measure $\mu$ on $(0,\infty)$.
The constants in the bounds below may depend on the fixed
profile and exponent.

\paragraph{The walk.}
Weight each child by the number of cells in its subtree,
including itself if it is a cell. At a cell also allow stopping
with weight one. Take a sole option with certainty. Otherwise,
for each option with fraction $\alpha$ of the total weight, prescribe
a probability of at least $h(\alpha)=\phi(\alpha/(1-\alpha))$. Indeed, setting
$t=\alpha/(1-\alpha)$ gives $\alpha h'(\alpha)/h(\alpha)=(1+t)S(t)$.
Thus $h(\alpha)/\alpha$ is nondecreasing through $1/2$, where it equals one.
If all weight fractions $\alpha_i$ are at most $1/2$, then
$\sum_i h(\alpha_i)\le\sum_i \alpha_i=1$. If $1/2<\alpha_j<1$, the other
lower bounds sum to at most $h(1-\alpha_j)=1-h(\alpha_j)$ by the ratio bound.
Distribute any slack equally. These probabilities depend only
on the rooted piece.

The result below holds for arbitrary starting cells. Choosing
diameter endpoints later will reduce the number of starting pairs
to at most four for each ordered pair of pieces.

\begin{proposition}[Joint prediction along a path]\label{prop:joint-cuts}
For the function $\phi$ and exponent $\gamma$ specified above,
assume \eqref{eq:walk-derivatives}, \eqref{eq:walk-abel} and
log-convexity of $K$. For distinct starting cells $x,y$ of a shape $X$ of
area $n$ and any subset of the internal cells on their incidence
path, the corresponding splits satisfy
\[
 \sum_i (p_i p'_i)^{-\gamma}\le C_\lambda n,\qquad
 C_\lambda=(1-2\lambda)^{-1}.
\]
\end{proposition}

\subsection{An integral estimate on an interval partition}
Project the cells onto the path between the two starting points.
Give each path node an interval whose length is the number of cells
projecting to it, omitting nodes of zero mass. The two walks pass
these intervals in opposite orders. For a target at $x$, each other
interval contributes a factor determined by its length and its
distance from $x$.

\begin{lemma}[Integrated prediction cost]\label{lem:intervals}
For $K$ as above and a finite interval partition $(I_i)$ of
$[0,n]$ with lengths $b_i>0$, ignoring endpoints, put
\[
 W(x)=\prod_{i:x\notin I_i}
 \left(1+K(\operatorname{dist}(x,I_i)/b_i)\right).
\]
Then
\[
 \int_0^n W(x)\,dx\le\frac{n}{1-2\lambda}.
\]
\end{lemma}
\begin{proof}
Index the intervals by $1,\ldots,m$. Off the partition points,
\[
 W(x)=\sum_{A\subseteq\{1,\ldots,m\}} W_A(x),\qquad
 W_A(x)=
 \begin{cases}
 0,&x\in\bigcup_{i\in A}I_i,\\
 \displaystyle\prod_{i\in A}K(\operatorname{dist}(x,I_i)/b_i),
   &\text{otherwise}.
 \end{cases}
\]
All terms are integrable. Near a partition point on either
side at most one factor can be unbounded, and $K$ is integrable.

The empty subset contributes $n$. We will charge each gap in a
nonempty subset to its adjacent selected intervals. A charge to
$J$ will involve the product with $J$ deleted, evaluated inside
$J$. This lets us sum the charges by expanding $W$ again.

\emph{The cost of one gap.}
For a gap of length one we interpolate between points a quarter
of the way into its two neighbours. The fraction in the integral
below is the coefficient of the left endpoint of this chord.
Let $j,k>0$ be the two interval lengths around a unit gap
and put $b=k/(1+\sigma j)$.
Substitution $t=j/y$ gives
\begin{align*}
 &\frac{w(1/b)}j\int_0^1
 \frac{1+\sigma k-t}{1+\sigma(j+k)}K(t/j)K((1-t)/k)\,dt\\
 &\qquad=\int_j^\infty
 \frac{\sqrt{1+\sigma j}\,\Psi(y)\Psi(ky/(y-j))}
 {(1+\sigma y)\sqrt{y-j}}\,dy
 \le \lambda\Psi(b).
\end{align*}
To see the inequality insert the representation twice, with parameters
$r,u$ respectively. The inner integral vanishes unless $u>k$ and
$a=ju/(u-k)<r$. When both inequalities hold it equals
\[
 \sqrt{\frac{1+\sigma j}{u-k}}
 \int_a^r\frac{dy}{(1+\sigma y)\sqrt{(r-y)(y-a)}}
 =\frac{\pi}{\sqrt{(1+\sigma r)(u-b)}}.
\]
Use $y=(a+rz^2)/(1+z^2)$ and
$(1+\sigma a)(u-k)=(1+\sigma j)(u-b)$.
This separates the two variables. Dropping the support restrictions
except $u>b$ gives the bound by Tonelli, since
\[
 \lambda=\int_0^\infty\frac{\Psi(y)}{(1+\sigma y)\sqrt y}\,dy
 =\int_0^\infty\frac{\pi\,\mu(dr)}{\sqrt{1+\sigma r}}
\]
by the same substitution with $a=0$. Undoing the prefactor,
the integral over the gap
is at most $\lambda j K((1+\sigma j)/k)$.

\emph{Summing the charges.}
Consider a positive gap between consecutive selected intervals
$J,J'$. Rescale the gap to $(0,1)$, with $J=[-j,0]$ and
$J'=[1,1+k]$. The product of the other selected kernels is
convex between $-\sigma j$ and $1+\sigma k$ by log-convexity.
Bound it by its chord. The left coefficient is precisely the
fraction in the gap calculation above. Thus, restoring lengths, the
left contribution is at most $\lambda |J|$ times the term
with $J$ deleted, evaluated a quarter of the way into $J$
from its right edge. The right contribution satisfies the
reflected bound at $J'$. An exterior gap costs at most
$\lambda$ times the corresponding length and deleted term,
by monotonicity of the remaining kernels toward the exterior.

For each deleted interval and remaining subset there is at most
one such charge from each side. The deleted term is convex
inside the interval. Its values at the two quarter points are
bounded by its averages on the respective halves. Thus both
charges together cost at most $2\lambda$ times its integral
there. Summing over the remaining subsets recovers $W$ on each
deleted interval. Summing over the partition and adding the
empty subset gives
\[
 \int_0^n W(x)\,dx\le n+2\lambda\int_0^n W(x)\,dx .
\]
Since $2\lambda<1$, the claim follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:joint-cuts}]
In the thirteen-cell chain, each walk must pass six cells to
reach the shared seventh cell from its own end.
For a general shape $X$, project each cell onto its nearest node
on the incidence path from $x$ to $y$. In path order let $b_j$
count the cells projecting to the $j$th node of positive mass.
This includes the cell itself at every cell node. A skipped block
of zero mass has no competing option. Write $s_j$ for the right
endpoints, with $s_0=0$ (Figure~\ref{fig:prediction}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/prediction.png}
\caption{Continuation masses for the split in Figure~\ref{fig:diameter-split}.
From $a$ the walk in $P$ continues towards four cells, including all
three at $I_i$. From $y$ the walk in $Q$ continues towards three cells,
including just the copy of $z$ from $I_i$. Arrow lengths measure mass.}
\label{fig:prediction}
\end{figure}

For a target cell at index $i$, continuation from $j<i$
has mass $s_i-s_j$ against competing mass $b_j$. From the right,
continuation at $j>i$ has mass $s_{j-1}-s_i+1$, since only the
copied cell remains of the target interval. The walk from the
right therefore stops with certainty upon reaching the target.

Write $\xi=s_i-r$ with $0<r<b_i$. To the left of the target the
distances from $\xi$ to the competing intervals are smaller than
those from $s_i$. Thus their factors in $W(\xi)$ dominate the
inverse continuation probabilities raised to $\gamma$, by
monotonicity and $\phi^{-\gamma}=1+K$. To the right the probabilities
are evaluated using distances from $s_i-1$, so for $r\le1$ the
same comparison holds.

For $r>1$ we bound the cost of the shift. At distance $u>0$
from an interval of length $b$, \eqref{eq:walk-derivatives} gives
\[
 \left|\frac{d}{du}\log\phi(u/b)^{-\gamma}\right|
 \le\frac{7\gamma}{2}\left(\frac1u-\frac1{u+b}\right).
\]
At $\xi=s_i-r$ the distances to the successive right intervals
start at $r$ and each increases by the preceding length. Thus
the sum telescopes to at most $7\gamma/(2r)$. Integrating from
one to $r$ costs at most $r^{7\gamma/2}$ multiplicatively.

The remaining cost is that of stopping on the left. For $b_i\ge2$,
integrating $S\le8/5$ below one from $1/(b_i-1)$ to one gives
\[
 \phi(1/(b_i-1))\ge\tfrac12(b_i-1)^{-8/5}.
\]
Hence the combined stopping and shift cost is at most
$2^\gamma b_i^{(8/5+7/2)\gamma}\le b_i$, since
$(1+8/5+7/2)\gamma<1$. Both costs are one for $b_i=1$.
Averaging $(p_i p'_i)^{-\gamma}\le b_i W(\xi)$ on its target
interval bounds the left side by $\int_{I_i} W$. Sum over the
disjoint targets and apply Lemma~\ref{lem:intervals}.
\end{proof}

\subsection{The diameter moment and the cumulative sum}
Choose the specified diameter of each shape $X$. If it is long,
the prediction estimate forces $X$ to receive substantial weight
from many pairs of pieces. We first sum this weight with an auxiliary
factor $\omega$, which will later allow us to penalize large diameters.
Write $b$ for the order of the diameter moment, with
\[
 d_X=(\Delta(X)-1)_+,\qquad a=1/\gamma,\qquad b=1+a,\qquad
 \rho=a/b .
\]
For any nonnegative weight $\omega$ satisfying
$\omega(X)\le\omega(P)\omega(Q)$ at these splits, we claim that
\begin{equation}\label{eq:split-moment}
 \sum_{1\le |X|\le M}R^{|X|}\omega(X)\frac{d_X^b}{|X|^a}
 \le 4\kappa C_\lambda^a
 \left(\sum_{2\le |P|<M}R^{|P|}\omega(P)\right)^2 .
\end{equation}
Indeed, every internal cell gives two proper pieces with at least
two cells each. For $d_X>0$, Jensen's inequality for $t^{-a}$
over exactly $d_X$ targets and Proposition~\ref{prop:joint-cuts} give
\[
 \sum_i p_i p'_i\ge d_X\left(\frac{d_X}{C_\lambda |X|}\right)^a.
\]
Sum the prediction probabilities over ordered pairs of pieces.
There are at most four starting pairs for each ordered pair of
pieces. For each starting pair the total probability is at most
one by recovery, and $R^{|X|}=\kappa R^{|P|}R^{|Q|}$. This proves
\eqref{eq:split-moment}.

\begin{theorem}[Cumulative power saving]\label{thm:aggregate-power}
For a profile satisfying the hypotheses of
Proposition~\ref{prop:joint-cuts}, put $\beta_\gamma=(1-\gamma)/2$.
Then
\[
 V_N\ll N^{\beta_\gamma}\quad(N\ge1),\qquad
 U(s)\ll(1-s)^{-\beta_\gamma}\quad(0\le s<1).
\]
In particular a law $B_h\sim A_0\kappa^h h^{-\theta}$ with
$A_0>0$ requires $\theta\ge 1-\beta_\gamma$.
\end{theorem}
\begin{proof}
Take $\omega=1$. For $M=2N+1$, renewal restart
\eqref{eq:restart} gives $V_M-V_N\le V_N$.

The two area conventions enter at different steps. A join
adds a connector to disjoint shores, giving area $i+j+1$.
The moment bound \eqref{eq:split-moment} counts the cut cell
in both pieces, recovering an output of area $i+j-1$ from
pieces of sizes $i,j$.

For $N=2k\ge8$, apply Theorem~\ref{thm:bound} to every ordered
pair with both areas in $(k,2k]$.
Twice the smaller area exceeds the larger plus one, so both shores
exceed a third of the output area. By Lemma~\ref{lem:chain} the candidates
lie on a path. Each candidate pivot has degree
two in the incidence tree. Extend the path of candidates at both
ends into the unused branches to cell endpoints, taking both branches
for a single candidate. Thus at most $d_X$ pivots occur. For each
pivot the order is unique since shifting the first shore one step
east creates contact, excluding forward separation in reverse order.
The offset is then determined. Each output has area in $(N,M]$.
The bounding box and coordinate symmetry give mean row span at
least $\sqrt h$ at area $h$. At fixed input areas this gives at least
$\sqrt{2N}$ offsets on average. Each join multiplies the product of
the input weights by $R$.
With $Z=V_N-V_k$ and output areas restricted to $(N,M]$,
H\"older's inequality and \eqref{eq:split-moment} give
\begin{align*}
 R\sqrt{2N}\,Z^2
 &\le\sum_{N<|X|\le M} R^{|X|} d_X\\
 &\le M^\rho
 \left(\sum_{N<|X|\le M}R^{|X|}\frac{d_X^b}{|X|^a}\right)^{1/b}
 (V_M-V_N)^\rho
 \ll N^\rho V_N^{2-\rho}.
\end{align*}
At a dyadic record $N$ of $V_N/N^{\beta_\gamma}$, meaning that this
ratio dominates its values at all smaller powers of two, we have
$Z\ge (1-2^{-\beta_\gamma})V_N$. Thus $V_N^\rho\ll N^{\rho-1/2}$.
Since $\rho-1/2=\rho\beta_\gamma$, all record values are bounded,
including the finitely many below eight. Monotonicity of $V_N$
extends the estimate to every cutoff.

Finally let $J$ have law $\Prob(J=j)=(1-s)s^j$ for $j\ge0$.
Summing the nonnegative series gives $U(s)=\E V_J$.
Since $V_0=1$, concavity gives
$U(s)\ll\E[(J+1)^{\beta_\gamma}]\le(1-s)^{-\beta_\gamma}$.
Summing a pure power law on $[N/2,N]$ gives the restriction on $\theta$.
\end{proof}

\begin{corollary}[Diameter tail]\label{cor:diameter}
Under the hypotheses of Theorem~\ref{thm:aggregate-power} put $D=\beta_\gamma+1/2$ and $p=2/\gamma=1/(1-D)$.
There exist $c,C_0>0$ such that
\[
 \sum_{2\le |X|\le N}R^{|X|}
 \exp\left(c\,\frac{\Delta(X)^p}{(|X|-1)^{p-1}}\right)
 \le C_0 N^{\beta_\gamma}.
\]
\end{corollary}
\begin{proof}
Put $E(X)=\Delta(X)^p/(|X|-1)^{p-1}$ for $|X|\ge2$ and set
$E(X)=0$ for a singleton. The diameter split satisfies
$E(X)\le E(P)+E(Q)$ by convexity with the additive reduced
areas $|P|-1,|Q|-1$ as weights. Thus \eqref{eq:split-moment}
applies to $\omega=\exp(cE)$.

Call the sum $Z_N$ and choose $c=T^{-p}$ with $T\ge8$.
Induct on $N$ to prove $Z_N\le K_0 N^{\beta_\gamma}$.
The range $\Delta\le T(|X|-1)^D$ costs at most
$eV_N\le C_1N^{\beta_\gamma}$. In its complement on a shell
$m/2<|X|\le m$ we have $d_X\ge\Delta/2$ and $d_X^b/|X|^a\gg T^b m^{\beta_\gamma}$
since $Db-a=\beta_\gamma$. Apply \eqref{eq:split-moment} at
$\lfloor m\rfloor$ with the induction hypothesis at the
strictly smaller cutoff. The shell costs $O(T^{-b}K_0^2m^{\beta_\gamma})$.
Summing at $m=N,N/2,\ldots$ through area two gives
$Z_N\le(C_1+C_2 T^{-b}K_0^2)N^{\beta_\gamma}$. Take $K_0\ge2C_1$
and then $T$ sufficiently large. The constants are independent
of $T$, and $Z_1=0$ starts the induction.
\end{proof}

\subsection{Choosing the exponent}\label{sec:cubic-abel}

A larger $\gamma$ gives a smaller cumulative exponent
$\beta_\gamma$, but it increases the integral of $K$ for a fixed
rule $\phi$. We use a cubic polynomial to specify the kernel
for $t\ge1$. Complementarity then determines $\phi$ on the other
half of its domain. The rational coefficients below give one
choice for which the Abel measure is nonnegative and the integral
stays strictly below $1/2$. We need only feasibility and make no
claim of optimality. The constant $c$ is fixed by $\phi(1)=1/2$.

\begin{lemma}[Cubic profile]\label{lem:cubic-profile}
Put
\[
 \gamma=\frac{26}{203},\quad \nu=\frac1\gamma,\quad
 f(t)=1+dt+et^2+ht^3,\quad (d,e,h)=(.095,.060,.036),
\]
\[
 c=\frac{5(2^\gamma-1)}{4f(1)},\qquad
 y(t)=\frac{ct^{3/2}f(t)}{1+t/4},\qquad
 \phi(t)=
 \begin{cases}
 1-(1+y(t))^{-\nu},&0<t\le1,\\
 (1+y(1/t))^{-\nu},&t\ge1 .
 \end{cases}
\]
Then $\phi$ satisfies the hypotheses of Proposition~\ref{prop:joint-cuts}
with $K=\phi^{-\gamma}-1$ and
$\lambda=\int_0^\infty K(t)\,dt<.499964$.
\end{lemma}

The proof is in Appendix~\ref{app:cubic-checks}. Since
$26/203<10/61$ and $(1-2\lambda)^{-1}<14000$, this choice gives
\[
 \sum_i(p_i p'_i)^{-26/203}\le14000n,\qquad
 \beta_\gamma=\frac{177}{406},\qquad D=\frac{190}{203}.
\]
For clarity we retain denominator $406$ in the area exponents
when comparing them. The estimate is asymptotic. For example,
the upper bound $14000$ for $C_\lambda$ gives a factor
$14000^{203/26}$ between $2\cdot10^{32}$ and $2.4\cdot10^{32}$
in \eqref{eq:split-moment}. In particular the cumulative bound follows. To obtain a bound at a
single area we will apply the diameter tail inside a fragment of a
shape.

\section{Short intervals, boundary changes and successive counts}
\label{sec:short-intervals}

Suppose that the normalized row total $v_n$ has a high peak.
How much mass must lie near it? Two estimates give opposite
constraints on that mass. The fragment between two possible
joining cells limits how many joins can contribute to a short
interval. Independent changes on the boundary prevent the peak
from being too narrow. Their natural meeting point is an interval
of length $\sqrt n$. On this scale the second differences of
$\log v_n$ can accumulate only a bounded downward correction.

Use the exponent $\gamma=26/203$ of Lemma~\ref{lem:cubic-profile}
in Theorem~\ref{thm:aggregate-power} and Corollary~\ref{cor:diameter}.
Throughout this section put
\[
 \beta_\gamma=\frac{1-\gamma}{2}=\frac{177}{406},\qquad
 D=\beta_\gamma+\frac12=\frac{190}{203},\qquad
 p=\frac1{1-D}=\frac{203}{13}.
\]
This proves the cumulative estimate of Theorem~\ref{thm:cubic-abel}.
We now turn to the pointwise one.

\subsection{Short area intervals}
We need a diameter bound simultaneous over all ways of cutting out a
middle fragment. For integers $k\ge1$ and $h\le4k+1$ call a shape of area
$h$ good at scale $k$ if, in every partition into three nonempty
benzenoids, each part $F$ of area $l$ satisfies
\[
 \Delta(F)\le A l^D(\log(2k))^{1/p}.
\]
For a sufficiently large absolute $A$, the exceptions at each $h$
have total weight at most $(2k)^{-12}$, giving each shape weight $R^h$.
Indeed a violating part has $l\ge2$ and total weight at most
$C_0 l^{\beta_\gamma}(2k)^{-cA^p}$ at size $l$ by the corollary, since
$Dp=p-1$. Each other part has total weight at most one at its
size. There are at most $h^2$ size triples, three choices of
a violating part and three labelled trees connecting the parts.
For each tree edge, two contacting cells and a direction fix
the relative translation in at most $6h^2$ ways. Summing this
overcount proves the assertion.

A pivot is a cell whose deletion leaves two connected components both
of area greater than $h/3$. An ordered pivot split specifies the pivot
and an ordering of these two components, called its shores.

\begin{lemma}[Local pivot count]\label{lem:local-pivots}
With $D=190/203$ and $p=203/13$, for a good shape the number of ordered pivot splits whose
first area lies in any interval of $m\ge1$ consecutive integers
is $O(m^D(\log(2k))^{1/p})$.
\end{lemma}
\begin{proof}
The pivots lie on one path by Lemma~\ref{lem:chain}.
Fix one order along the path, taking the initial shore first.
Its size strictly increases along the path. If at most one pivot
qualifies, the bound is immediate. Otherwise let $a,b$ be the
first and last selected pivots, with initial shores $A,B$.
Each shore is hole-free. Indeed the opposite shore contains a cell
whose neighbour lies outside the shape. To see this, choose a signed
coordinate which somewhere on that shore exceeds its value at the
pivot, maximize it there, and step once in an increasing direction.
The step cannot enter another component or the pivot. Removing the
opposite shore and the pivot therefore adds a connected vacant set
touching the exterior. The chain order gives
$A\cup\{a\}\subseteq B$. Retain both endpoint cells in the fragment
\[
 F=(B\setminus A)\cup\{b\},\qquad |F|=|B|-|A|+1\le m .
\]
This convention includes adjacent pivots. A cut with its pivot
retained on each side gives two connected pieces sharing precisely
the pivot hexagon. Euler additivity makes both hole-free.
Intersect the final piece at $a$ with the initial piece at $b$,
in each case retaining the pivot. This gives $F$, and a missing
cell can escape through the complement of at least one piece.
Any path from $a$ to $b$ can be trimmed to $F$ by removing
excursions into $A$ and the final shore at $b$, which return
through the same pivot. Every cell of $F$ connects to $a$ by
the same trimming. Thus the unavoidable cells between $a,b$ in
$F$ are exactly those in the full shape. They include every
intermediate pivot.

The two outer shores and $F$ form a partition into three pieces.
The incidence path in $F$ contains at most $1+\Delta(F)$ cells.
Goodness gives $\Delta(F)\ll m^D(\log(2k))^{1/p}$. Reversing the
order along the path counts the other choice of first shore.
\end{proof}

\begin{theorem}[Uniform short intervals]\label{thm:short-areas}
Put $D=190/203$ and $p=203/13$. For integers $1\le m\le n$ put $F(n,m)=\sum_{n<h\le n+m}u_h$
and $J(n,m)=\sum_{n<h\le n+m}v_h$. Then
\[
 \sqrt n F(n,m)\le J(n,m)\ll m^D(\log(2n))^{1/p}.
\]
\end{theorem}
\begin{proof}
The first inequality follows by coordinate symmetry and the bounding
rectangle. Fix $m$ and put $H_m=\sup_{n\ge m}J(n,m)/(\log(2n))^{1/p}$.
This is finite since Proposition~\ref{prop:span} gives $v_h\le\kappa/3$.
Join every ordered pair from the interval at all forward offsets
as in Theorem~\ref{thm:bound}. If the smaller and larger input
areas are $i,j$, respectively, then $2i\ge 2n+2>j+1$, so the
connector is a pivot. Weight each history by $R^{|X|}$ times the
row span of its output $X$. By \eqref{eq:offset-span} the sum of
output spans for inputs with row spans $a,b$ is at least $3ab$.
Thus the total weight is at least $3R J(n,m)^2$, with one factor
of $R$ for the connector.

Each pivot determines at most one history by
Theorem~\ref{thm:bound}. Its actual first shore has area in the
input interval. Good outputs at scale $n$ therefore obey the
multiplicity bound of Lemma~\ref{lem:local-pivots}. The others
cost $O(n^{-9})$ since there are $O(n)$ areas, each with exceptional
weight at most $(2n)^{-12}$, and the product of the number of ordered
splits and the output span is $O(n^2)$. The output areas run from
$2n+3$ to $2n+2m+1$. Thus
\[
 3R J(n,m)^2
 \ll m^D(\log(2n))^{1/p}
 \big(J(2n+1,m)+J(2n+1+m,m)\big)+n^{-9}.
\]
Divide by $(\log(2n))^{2/p}$ and take the supremum. Both new starts
lie between $2n$ and $4n$, so $H_m^2\ll m^D H_m+1$ and $H_m\ll m^D$.
\end{proof}

\subsection{Boundary changes and nearby areas}\label{sec:boundary-changes}
Here the boundary argument counts shapes with a marked cell or
a marked row. In the first case marking multiplies $B_n$ by $n$.
In the second the count is already $T_n$.

\begin{theorem}[Successive counts at fixed area]\label{thm:boundary-ratios}
For $\widehat W_n=nB_n$ or $T_n$, the second difference of $\log \widehat W_n$
at $n$ is bounded below by $-C/n$ for some constant $C$ and
all sufficiently large $n$. Both $B_{n+1}/B_n$ and $T_{n+1}/T_n$ tend to $\kappa$.
In particular $a_{n+1}/a_n\to1$ unconditionally.
\end{theorem}

There is a close precedent for the one-sided estimate. For
$\varphi_n=c_{n+2}/c_n$, Kesten
\cite[Theorem~2, (2.5), p.~962]{Kesten} proved
$\varphi_{n+2}\ge\varphi_n-C/n$ for large $n$.
Here the replacement changes the area by one and the estimate
applies to two different marked populations.
The next step compares adjacent areas by independently varying
well-separated boundary sites. Write $m_n=nB_n$. A removable cell
is one whose deletion leaves a nonempty benzenoid. For $n\ge2$
these are exactly the boundary cells that are not cutvertices.
Removing a boundary cell opens the new vacancy to the exterior.
Removing an interior cell leaves its six neighbours around a new hole.
Equivalently the occupied neighbours of a removable cell form one
nonempty proper cyclic arc. Indeed boundary deletion leaves no holes,
and Euler additivity at the removed hexagon identifies the number of
remaining components with the number of attachment arcs.

\begin{lemma}[Exponential cost of few removable cells]
\label{lem:removal-entropy}
There is a $c_0>0$ such that a uniform fixed area-$n$ benzenoid
has at least $n/8192$ removable cells except with probability
$O(e^{-c_0 n})$.
\end{lemma}
\begin{proof}
Write $s$ for the number of removable cells of a shape $P$. Its
boundary cells form a connected set. Along the exterior hexagon
boundary successive incident cells coincide or share an edge.
Filling the bounded vacant components of this boundary set recovers
$P$. A path from an interior cell to the exterior passes through a
boundary cell, whereas every vacancy of $P$ can escape to infinity.

Delete the nonarticulation cell leaves of the incidence tree to
obtain the block-cut tree, again counting bridges as blocks.
A cyclic block has at least three cells on its outer cycle. Write
$b$ for its number of boundary cells and $k$ for its number of
articulation cells of the full graph. All $k$ are boundary cells of
the block, since a cell surrounded there by its six neighbours has no edge
outside the block. The other $b-k$ are counted in $s$, since their
neighbours in the whole shape are exactly their block neighbours.
These contributions are disjoint. Each leaf block supplies a distinct
removable cell, including a bridge leaf's endpoint. The sum of
$(\deg-2)_+$ over the tree is at most $s$ by the tree degree sum.
Each cyclic block with $k\le2$ contributes at least one to $s$, and
those with $k\ge3$ number at most $s$. Thus the number of cyclic
blocks is at most $2s$ and $\sum b\le s+2(2s)+s=6s$. The single
block case satisfies the same bounds directly.

Take a spanning tree of the boundary cells rooted at their
lexicographic minimum. Flag the root, the boundary cells in cyclic
blocks, and the remaining vertices of cell-graph degree other than
two. Outside cyclic blocks endpoints number at most $s$, and
vertices of degree at least three contribute to the excess degree of
the block-cut tree. There are at most $8s+1$ flags. Each unflagged
vertex has two incident bridges. Both other endpoints are boundary
cells (the six neighbours of an interior cell give a wheel with no
incident bridge), and both edges must be in the spanning tree.
After arrival from the parent, there is one child. Among the six
steps the reverse step and the two steps forming a triangle with the
parent are excluded, leaving three choices. A flag uses at most
$2^6=64$ choices for the subset of child directions. Reading these
symbols in queue order with children sorted lexicographically recovers
the tree from a root at the origin, hence the entire shape.

For a tree of $v\le n$ cells and $j$ flags there are at most
$\binom vj64^j3^{v-j}$ codes. If $s\le n/8192$, use
$j\le n/1024+1$ and $z=1/4096$. Summing over $v$ gives at most
$(n+1)z^{-1}[z^{-1/1024}(3+64z)]^n$. The base is
$4096^{1/1024}\cdot193/64<(17/16)\cdot193/64<7/2$,
since $(17/16)^{16}>2$. Now $\kappa>7/2$ by Proposition~\ref{prop:growth},
so the growth limit proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary-ratios}]
Use two anchored populations $\widehat W_n$. To count $m_n$ put a marked cell
at the origin. To count $T_n$ mark an occupied row and put its leftmost
cell at the origin, forbidding occupancy at $(x,0)$ for $x<0$. Both
have growth constant $\kappa$ and are nondecreasing. To see the
monotonicity, append one cell east of the highest cell in the
rightmost column. It is the only new
rightmost cell, its attachment is a single arc, and the row span and
original anchor are preserved. Each unanchored shape has at most $n$
anchors of either type, so the exponentially small exception in
Lemma~\ref{lem:removal-entropy} remains exponentially small.

Assign independent continuous uniform labels to all lattice sites.
Keep sites with labels smaller than those of all six neighbours,
omitting the origin and forbidden sites. This gives a random
independent set $M$ with the same law at all areas. Fix $M$. Erase
every occupied site of $M$ whose occupied neighbours are one nonempty
proper arc. The resulting core is legal because the arc keeps connectivity
and the new vacancy can escape to infinity. Eligibility at all
sites of $M$ is unchanged because their neighbours are outside $M$.
From the core one may independently choose any subset of its $L$
eligible mask sites, each attaching along one arc. These are precisely
the shapes of that fibre. Its weight is $\binom Lk$ at area $n$,
where $k$ is $n$ minus core size and off-support weights are zero.
In particular the fibres for three successive areas have a common
indexing by mask and core. All anchored shapes at those areas and
the neighbours of their cells lie in a common finite box, so we may
average over finitely many restrictions of $M$.

There exists $\delta>0$ such that except with exponentially small
probability over the uniform anchored shape and random mask,
$k\ge\delta n$. From the large removable set discard the anchor and
greedily select sites at pairwise lattice distance at least three.
Each choice excludes at most 19 sites. None is forbidden. On this
subset the local-minimum events are independent with probability
$1/7$ each. A binomial tail bound proves the assertion.

It suffices to control the occupied count $k$. Retain the fibres
with $k\ge\delta n$ and positive central weight. Write $\ell,m,r$
for the weights at $n-1,n,n+1$ on such a fibre, each multiplied
by the probability of its mask. Put $u=L-k$. The Pascal ratios
$(u+1)\ell=km$ and $(k+1)r=um$ imply
\[
 (k+1)(m^2-\ell r)=m(m+\ell),\qquad
 (k+1)(m-\sqrt{\ell r})\le m+\ell .
\]
The inequality follows by dividing by $m+\sqrt{\ell r}$ and
includes $u=0$. Since $\sum\ell\le \widehat W_{n-1}\le \widehat W_n$ and the omitted
central weight is exponentially small relative to $\widehat W_n$, summing
over the retained fibres and applying Cauchy--Schwarz gives
\[
 \sqrt{\widehat W_{n-1}\widehat W_{n+1}}\ge\sum\sqrt{\ell r}
 \ge \widehat W_n\left(1-\frac{1+2/\delta}{n}\right)
\]
for all sufficiently large $n$. Write $h_n=\log \widehat W_n$ and
$d_n=h_{n+1}-h_n$. Taking logarithms gives
$d_n-d_{n-1}\ge-C/n$ eventually, and
$h_n/n\to\log\kappa$. If $d_n\ge\log\kappa+\epsilon$ infinitely
often, summing the lower bound gives $d_j\ge\log\kappa+\epsilon/2$
throughout $[n,(1+\alpha)n]$ for fixed sufficiently small $\alpha>0$.
The secant slope on that interval tends to $\log\kappa$, a contradiction.
For $d_n\le\log\kappa-\epsilon$, summing backwards gives the
corresponding upper bound on $[(1-\alpha)n,n]$. The conclusion for
$m_n$ and $T_n$ yields both stated ratios, using
$B_{n+1}/B_n=(m_{n+1}/m_n)n/(n+1)$. Their quotient gives
$a_{n+1}/a_n\to1$.
\end{proof}

\subsection{The pointwise bound}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:cubic-abel}]
Put $g_j=\log v_j$. The proof of
Theorem~\ref{thm:boundary-ratios} for the row-marked population
gives
\[
 g_{j-1}-2g_j+g_{j+1}\ge-C/j
\]
for all sufficiently large $j$. The linear term $j\log R$ cancels.
It is this quantitative inequality that controls narrow peaks.
Let $w=\lfloor\sqrt n\rfloor$. For large $n$ and $1\le h\le w$,
sum with triangular weights to obtain
\[
 g_{n-h}+g_{n+h}-2g_n
 =\sum_{|i|<h}(h-|i|)(g_{n+i-1}-2g_{n+i}+g_{n+i+1})
 \ge -2Ch^2/n .
\]
Thus $v_{n-h}v_{n+h}\ge e^{-2C}v_n^2$.
The arithmetic-geometric mean inequality
and Theorem~\ref{thm:short-areas} now give
\[
 2we^{-C}v_n
 \le\sum_{j=n-w}^{n+w}v_j
 =J(n-w-1,2w+1)
 \ll w^D(\log(2n))^{1-D}.
\]
Here $n-w-1\asymp n$ and $2w+1\le n-w-1$ eventually.
Division by $w$ gives exponent $-(1-D)/2=-13/406$ for $v_n$,
with logarithmic exponent $1-D=13/203$. Coordinate interchange
and the bounding rectangle give $v_n\ge\sqrt n\,u_n$, so the exponent for
$u_n$ is $-1/2-13/406=-216/406$. Enlarge the constants for the finitely many small areas.
\end{proof}

\subsection{A rate for the ratio limit}
\label{sec:ratio-rate}
To compare counts before and after removing a small piece we
need uniformity over a growing range of areas. We first give a
deterministic way of choosing such a piece.

\begin{lemma}[Splitting at a prescribed scale]\label{lem:scale-split}
For integers $2\le r\le n/4$, every area-$n$ benzenoid has a
partition into two benzenoids, one of area in $[r,3r]$.
\end{lemma}
\begin{proof}
It suffices that both parts be connected and both touch the original
vacant exterior. Indeed the complement of either then consists of
that exterior together with the other part, which is connected to it.

Root the incidence tree at a boundary cell. Choose a deepest node
with at least $r$ cells in its subtree. If it is a cell, it has at
most three child blocks, since consecutive occupied neighbours
belong to one block and there are at most three runs around the
six-cycle. The subtree has at most $1+3(r-1)$ cells, so the node
is not the root. Take all these cells. The complement is connected
and contains the root. The chosen cell is a cutvertex, hence on
the boundary.

If the node is a block, group each child cell with all its
descendants. Each group has fewer than $r$ cells, and together
they have at least $r$, so this is not a bridge. Its parent cell
$t$ is either the root or a cutvertex. It lies on the outer face
of the block, since a vacancy adjacent to it can escape to infinity.
Choose a neighbour $s$ along that face. It too has a vacant
neighbour, since otherwise the wheel on its six neighbours would
belong to the same block by maximal two-connectivity and surround $s$.

Use an $st$-numbering of the block in the sense of Lempel,
Even and Cederbaum, so that every intermediate
cell has both an earlier and a later neighbour
\cite[Section~2.1]{CRS}. Here is the construction for the
chosen edge. Start with a cycle through
$st$ ordered along its other arc. Any component of the unordered
vertices has at least two attachments to the ordered ones by
two-connectivity. Insert the internal vertices of a path through
it between two attachments, immediately after the earlier attachment
and in order towards the later one. This preserves the property.
Now take the first prefix of groups totalling at least $r$.
It has fewer than $2r$ cells and stops before $t$. Both parts
are connected by the ordering, and contain $s,t$ respectively.
Thus each part touches the original vacant exterior as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratio-rate}]
We will bound the change of $\log u_n$ over $\sqrt{n\log n}$
steps. On this scale the accumulated second-difference error
and the logarithm of the number of placements are both $O(\log n)$.
A pair of pieces admits at most $6n^2$ placements meeting along
an edge, by specifying the two cells and the direction.
Lemma~\ref{lem:scale-split} therefore gives, for some $r\le a\le3r$,
\[
 u_n\le 6n^3 u_a u_{n-a}.
\]
Taking $r=\lfloor n/4\rfloor$ makes both indices at least $n/5$
for large $n$. Put $w_n=n^4u_n$. Since
$6n^7\le(n/5)^8\le a^4(n-a)^4$ eventually, we obtain
$w_n\le w_a w_{n-a}$. Every sufficiently large integer $L$ admits an
$h\in[L/5,L]$ with $w_h\ge1$. Otherwise the maximum $q$ of $w_h$
there is below one. Splitting any $m>L$ recursively until the
indices are at most $L$ gives at least $m/L$ terminal indices,
all in this interval. Then $w_m\le q^{m/L}$ contradicts
$w_m^{1/m}\to1$.

Write $g_n=\log u_n$ and $d_n=g_{n+1}-g_n$.
Theorem~\ref{thm:boundary-ratios} gives $d_n-d_{n-1}\ge-C/n$
after removing the pointing factor. Put
$L=\lceil\sqrt{n\log n}\rceil$. For the preceding $h$,
supermultiplicativity and summation of this difference bound give
\[
 -hd_n-O(h^2/n)\le g_{n-h}-g_n\le -g_h\le4\log L .
\]
Indeed each previous slope $d_{n-i}$ is at most $d_n+O(i/n)$
for $1\le i\le h$, and $u_n\ge u_{n-h}u_h$. Since $h\ge L/5$,
this gives $d_n\ge -C_1\sqrt{(\log n)/n}$ at every large $n$.

Apply the split inequality at $m=n+L$ with $r=L$. Since
$u_a\le1$ and $n-2L\le m-a\le n$, summing the lower bound just
proved yields
\[
 Ld_n-O(L^2/n)\le g_{n+L}-g_n
 \le g_{m-a}-g_n+\log(6m^3)\le C'\log n .
\]
The left inequality uses $d_{n+i}\ge d_n-O(i/n)$ for $0\le i<L$.
Division by $L$ proves the upper bound. Replacing $g_n$ by $\log v_n$
changes each of the increments $g_{n-h}-g_n$ and $g_{n+L}-g_n$
by $O(\log n)$ since $1\le T_n/B_n\le n$. Applying the same
second-difference bound to $\log v_n$ therefore bounds its forward
difference on both sides at the same rate. Finally, for $|j|\le n/2$,
\[
 \left|\log\frac{u_{n-j}}{u_n}\right|
 \ll |j|\sqrt{\frac{\log n}{n}}
\]
by summing the individual bounds. This gives the uniform comparison.
\end{proof}

\section{Lower bounds on proportional area windows}
\label{sec:proportional-windows}

The upper estimate in Theorem~\ref{thm:cubic-abel} leaves open
whether the normalized mass might become very small on some scales.
Here we prove Theorem~\ref{thm:explicit-window}. The key step is
the convolution bound, from which a quadratic generating function
will give the lower estimate on every sufficiently large scale.

To prove \eqref{eq:window-convolution}, we distribute one unit of
weight from each area-$n$ shape to ordered pairs of translation
classes. Both pieces must have area proportional to $n$. We bound
the \emph{load} of a pair, the total weight it receives from all
shapes, by counting how many ways its pieces could have been placed.

Why does the exponent $203/255$ appear? Suppose that we change
our rule for cutting a shape at a path length of $n^\zeta$ blocks.
If the paths with large pieces at both ends are short, a cut along
the outer cycle of a block restricts the relative translations.
After averaging over cuts, the load is $O_\delta(n^{\zeta+\delta})$
for arbitrarily small fixed $\delta>0$. On a long path, the two
walks of Section~\ref{sec:diameter} give a sum of recovery probabilities
at least a constant times $(n^\zeta)^{1+a}/n^a$, with $a=1/\gamma$.
The reciprocal bounds the load. Balancing the powers gives
\[
  \zeta=a-(1+a)\zeta,\qquad
  \zeta=\frac{a}{a+2}=\frac1{1+2\gamma}=\frac{203}{255}.
\]
We first prove the geometric and probabilistic estimates separately.
The choice of scale in Section~\ref{sec:balancing} explains the
small loss $\delta$ and the strict inequality $\eta>\zeta$.

\subsection{Cuts along the outer cycle of a block}

Let $U$ be a benzenoid of area $n\ge2$. Use the incidence tree of
Section~\ref{sec:diameter}, giving weight one to each cell node and
zero to each block node. For any block $H$, delete its node from
the tree. For each vertex $v$ of $H$, the cells in the component
containing $v$ form its \emph{bucket}. Thus this bucket consists of
$v$ and all branches attached to $H$ there. The buckets are
connected and partition $U$. The tree edge count gives
\[
 \sum_H (|H|-1)=n-1,\qquad \sum_H |H|\le 2(n-1),
\]
since every block has at least two vertices.

Draw the cell graph by joining the centres of adjacent cells.
For a two-connected block $H$ its outer face is bounded by a
simple cycle. Call its vertices outer and the remaining vertices
interior. For a bridge we take both endpoints in cyclic order
and there are no interior vertices.

\begin{lemma}\label{lem:window-boundary}
Each outer vertex of $H$ has a vacant neighbour in the full shape
$U$. Every lattice site strictly inside the outer cycle belongs to
$H$, and every interior vertex has all six neighbours in $H$.
In particular its bucket is a singleton.
\end{lemma}
\begin{proof}
If all six neighbours of an outer vertex were occupied, their
cycle together with the vertex would form a two-connected wheel.
It contains an incident edge of $H$, so that edge cannot be a
bridge. The union of two two-connected graphs sharing an edge
is two-connected, and maximality would place the wheel in $H$.
This contradicts the choice of an outer vertex.

Every cell outside $U$ can reach infinity through adjacent
vacant cells. Indeed, the tiling has three cells at each vertex,
and two cells meeting there also share an edge. A vacant lattice
path from inside the cycle to infinity would cross it in the
planar lattice graph, which is impossible. Hence all sites inside
are occupied. Along a straight lattice line through any such site
the first exits in opposite directions meet two distinct cycle
vertices. The intervening path belongs to $H$, since adding a
path between distinct vertices of a two-connected graph preserves
two-connectivity. Every neighbour of an interior site is likewise
inside or on the cycle. All edges between vertices of $H$ belong
to $H$ by maximality.
\end{proof}

Fix the vertical lattice direction. In $H$ each maximal vertical
run of $\ell$ interior vertices has an outer vertex immediately
above it and one immediately below it. Assign its lower
$\lfloor\ell/2\rfloor$ vertices to the lower end and the remaining
ones to the upper end. The \emph{group} of an outer vertex is its
bucket together with all assigned vertices. For a bridge we just
take the buckets. The groups are connected and partition $U$.
An outer vertex of bucket weight $w$ has group weight at most
\begin{equation}\label{eq:window-group}
 w+\frac{n-w}{2}+1=\frac{n+w}{2}+1 ,
\end{equation}
since it can be an endpoint of at most two runs.

Select any nonempty proper cyclic interval of groups as the
first piece $P$, and let $Q$ consist of the remaining groups.
Both pieces are connected, and each touches the original vacant
exterior by Lemma~\ref{lem:window-boundary}. The complement of
$P$ is the union of this exterior and $Q$, connected by that
contact. The same holds with the pieces exchanged. Thus both
pieces are benzenoids.

Write $D'_t(U)$ for the number of these ordered cuts with
$|P|,|Q|\ge t$. The crossing edges belong to the chosen block,
since edges outside it have both endpoints in a single bucket.
There is at least one crossing edge, so the cut recovers the
block and its restriction to the outer vertices recovers the
interval. In particular,
\[
 D'_t(U)\le\sum_H |H|^2\le 4n^2.
\]

\begin{lemma}\label{lem:window-initial}
For every sufficiently large $n$ and every $U$ of area $n$,
$D'_{n/8}(U)\ge1$.
\end{lemma}
\begin{proof}
Choose a centroid of the weighted incidence tree, a node whose
deletion leaves components of weight at most $n/2$. Such a node
exists by moving towards a component of weight greater than
$n/2$ whenever there is one. No step can reverse the preceding
step, so the procedure terminates.

At a centroid block every bucket weighs at most $n/2$.
By \eqref{eq:window-group}, each group weighs at most $3n/4+1$.
Use a single group of weight at least $n/8$ if one exists.
Otherwise the first prefix reaching $n/8$ weighs less than $n/4$.

At a centroid cell $v$ the branches are the components of the
cell graph with $v$ deleted. There are at most three, since each
contains a neighbour of $v$ and different components occupy
different runs on the surrounding six-cycle. A largest branch
has weight $s$ with $(n-1)/3\le s\le n/2$. In its incident block
the bucket at $v$ has weight $n-s$. The group at $v$ therefore
has a complementary interval of weight between $s/2-1$ and $s$,
by \eqref{eq:window-group}. This interval suffices for large $n$.
\end{proof}

\subsection{Locating the pieces when the active paths are short}

An incidence edge is \emph{active at $t$} if deleting it leaves
at least $t$ cells on each side. A path is active if all its
edges are active. Path lengths below count block nodes.
Figure~\ref{fig:active_paths} illustrates the two cutting rules.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/active_paths.png}
\caption{Two shapes of area $13$ at activity threshold $2$. On the left the
active subtree has a single block. Three consecutive outer groups,
including the centre assigned upwards, give $|P|=7$ and $|Q|=6$.
On the right the ten highlighted bridge blocks give nine choices of
shared cell between the end sets $X,Y$. The examples illustrate the
two cuts at a fixed threshold.}
\label{fig:active_paths}
\end{figure}

\begin{lemma}[Locating both pieces]\label{lem:locate-shores}
There is a point $q(P)$ in axial coordinates determined by each
benzenoid $P$, with $q(P+v)=q(P)+v$ for every translation $v$.
Let $b\ge2$ and $m\ge1$. Suppose every path in $U$ active at
$8b$ has at most $m$ blocks. For every cut $(P,Q)$ counted by
$D'_{64b}(U)$, with the pieces in their actual positions,
\begin{equation}\label{eq:window-box}
 \|q(P)-q(Q)\|_\infty^2\ll mD'_b(U).
\end{equation}
\end{lemma}
\begin{proof}
Fix such a cut. In particular $n\ge128b$. Root the incidence
tree at a centroid. The descendant weight beyond each edge is
at most $n/2$, and the edge is active at $8b$ precisely when
this weight is at least $8b$. The centroid together with these
active edges forms a subtree $T$. Each branch outside $T$
has fewer than $8b$ cells. The cut block belongs to $T$, since
otherwise the piece avoiding its bucket towards the centroid
would be contained in one such branch.

\emph{Counting intervals.}
For each block $H$ in $T$, choose a shortest cyclic arc $A_H$
of outer vertices whose groups have total weight strictly greater
than $n-2b$. Write $r_H$ for its number of vertices. Every cell
incident to $H$ along an active edge lies on the arc, since its
bucket alone weighs at least $8b$. Also $r_H\ge2$. At a centroid
block this follows from the bound $3n/4+1$ on group weights.
Any other block in $T$ has an active incidence with bucket
weight $w\in[8b,n-8b]$. Its group weighs at most $n-4b+1$
by \eqref{eq:window-group}, and every other group misses this
bucket.

Starting at any outer vertex, list the groups in cyclic order.
Let $i$ be the first prefix length at which the weight reaches
$b$ and $j$ the first at which it exceeds $n-b$. Groups $i$
through $j$ inclusive have total weight greater than $n-2b$,
so $j-i+1\ge r_H$. The prefixes of lengths $i,\ldots,j-1$
give at least $r_H-1$ cuts counted by $D'_b(U)$. Distinct
starts give distinct ordered intervals, and there are at least
$r_H$ starts. As different blocks give disjoint sets of cuts,
\begin{equation}\label{eq:window-arc-count}
 \sum_{H\in T}(r_H-1)^2\le D'_b(U).
\end{equation}
Here and below sums or unions indexed by $H\in T$ use only
block nodes.

\emph{A common box.}
Keep the vertices of $A_H$ and all interior runs whose two ends
belong to $A_H$. The resulting set $S_H$ is connected and lies
in the axial bounding box of $A_H$. Its coordinate ranges are
at most $r_H-1$. Put $S=\bigcup_{H\in T}S_H$. Consecutive
blocks on a path through $T$ share their intervening active
cell, which belongs to both arcs. Between two blocks the path
contains at most $m$ blocks, including the endpoints. Hence the
coordinate ranges of $S$ are at most
\[
 \max_{\pi}\sum_{H\in\pi}(r_H-1)
 \le \sqrt{mD'_b(U)}
\]
by Cauchy--Schwarz and \eqref{eq:window-arc-count}, with $\pi$
ranging over paths in $T$ between block nodes, including a
single block.

\emph{Components outside the box construction.}
In $H$, the omitted outer groups have total weight at most
$2b$. A run with a missing end has length at most twice the
number of sites assigned to missing ends plus one. There are
at most $4b$ such runs, since each missing outer vertex serves
at most two. Thus the vertices of $H$ outside $S_H$, together
with their off-block branches, have total weight at most
$2b+2(2b)+4b=10b$.

Every component of $U\setminus S$ therefore has at most $10b$
cells. Indeed, it either lies in a branch attached at a retained
site, of weight less than $8b$, or it meets the omitted vertices
of a block in $T$. To pass between two such blocks it would have
to cross a retained articulation.

On either piece $P$, the set $S\cap P$ has at most two connected
components. In the cut block the intersection of its arc with
the selected cyclic interval has at most two pieces. Every kept
half-run on this side attaches to its own end in those pieces.
All other retained blocks on this side attach through retained
articulations, since the path in $T$ from each of them to the
cut block remains on this side up to the attachment cell.
The intersection is nonempty since $P$ is connected and
$|P|\ge64b$. Each component of $P\setminus S$ has size at
most $10b<|P|/5$.

\emph{Choosing a point from one piece alone.}
For an arbitrary benzenoid $P$ consider all nonempty subsets
with at most two connected components whose removal leaves
components of size less than $|P|/5$. The full set qualifies.
Any two qualifying subsets $A,B$ intersect. Otherwise $B$ lies
in at most two components of $P\setminus A$. Remove those
entire components. Every remaining component meets $A$ by
connectivity, so there are at most two, and each avoids $B$.
The four parts would total less than $4|P|/5$, impossible.

For each coordinate take the maximum of the minima over the
qualifying subsets. This defines a point $q(P)$ commuting with
translation. In either coordinate the minimum on any one subset
is at most the maximum on every other by pairwise intersection.
Thus $q(P)$ lies in the axial box of every qualifying subset.
Applying this fact to $S\cap P$ and $S\cap Q$ puts both points
in the box of $S$, proving \eqref{eq:window-box}.
\end{proof}

\subsection{Locating a shared cell on a long active path}

Use the walk of Section~\ref{sec:diameter} with the cubic profile
of Lemma~\ref{lem:cubic-profile}. Put
\[
 \gamma=\frac{26}{203},\qquad a=\frac1\gamma=\frac{203}{26}.
\]
Write $p_P(x,z)$ for the probability of stopping at $z$ when
starting at $x$ in $P$. The distribution
\[
 r_P(z)=\frac1{|P|}\sum_{x\in P}p_P(x,z)
\]
is determined by $P$ alone and commutes with translation.

\begin{lemma}[Joint prediction along an active path]\label{lem:active-joint}
Fix $0<\xi<1/2$. Suppose an oriented path active at $\xi n$
contains $m\ge2$ blocks. Let $z_1,\ldots,z_{m-1}$ be the cells
between consecutive blocks. Split at $z_i$ as in
Section~\ref{sec:diameter}, keeping its side branches on the
initial side $P_i$ and copying just $z_i$ into $Q_i$. Then
\[
 |P_i|,|Q_i|\ge \xi n,\qquad
 \sum_{i=1}^{m-1} r_{P_i}(z_i)r_{Q_i}(z_i)
 \gg \xi^2\frac{(m-1)^{1+a}}{n^a}.
\]
\end{lemma}
\begin{proof}
Truncate the active path to its extreme blocks. Take the set
$X$ of cells on the outer side of the first edge, towards the
initial block, and $Y$ on the outer side of the last edge,
towards the terminal block. Both sets have size at least
$\xi n$ by activity. Each pair $x\in X$, $y\in Y$ has all
$z_i$ on its incidence path in the prescribed order, with
exactly the same splits. In particular $X\subset P_i$ and
$Y\subset Q_i$.

Fix these two starts and put $d=m-1$ and
$t_i=p_{P_i}(x,z_i)p_{Q_i}(y,z_i)$. Proposition~\ref{prop:joint-cuts}
applies to the selected internal cells of this path and gives
$\sum_i t_i^{-\gamma}\ll n$. Jensen's inequality yields
\begin{equation}\label{eq:fixed-start-joint}
 \sum_i t_i\ge d\left(\frac1d\sum_i t_i^{-\gamma}\right)^{-1/\gamma}
 \gg d^{1+a} n^{-a}.
\end{equation}
Average over $x,y$ independently and uniformly on $X,Y$.
For each summand the restricted averages factor. Replacing
them by uniform averages over $P_i,Q_i$ retains at least a
fraction $\xi$ on each side by positivity, since each piece
has at most $n$ cells. This proves the claim.
\end{proof}

\subsection{Balancing the two counts}\label{sec:balancing}

\begin{proof}[Proof of Theorem~\ref{thm:explicit-window}]
We use the short-path estimate up to $n^\zeta$ blocks and
the walk estimate beyond that length. Before choosing between
the two cuts we select a scale at which lowering the area
threshold by a factor of $64$ increases the number of cuts
by at most a small power of $n$.

Fix $0<\delta<\eta-\zeta$ and an integer $J>2/\delta$,
both depending only on $\eta$. Put
\[
 t_j=\frac{n}{8\cdot64^j}\quad(0\le j\le J).
\]
For each $U$ choose the first $j<J$ such that
$D'_{t_{j+1}}(U)<n^{(j+1)\delta}$. This is possible for all
large $n$ since $D'_{t_J}(U)\le4n^2<n^{J\delta}$. By
minimality and Lemma~\ref{lem:window-initial}, with $b=t_{j+1}$
we have
\[
 D'_{64b}(U)\ge n^{j\delta},\qquad
 D'_b(U)<n^{(j+1)\delta}.
\]
In particular $b\ge2$ for all sufficiently large $n$.

\emph{Short active paths.}
Suppose every path active at $8b$ has at most $n^\zeta$ blocks.
Give equal shares of a unit of weight to all $D'_{64b}(U)$ cuts,
recording the two ordered translation classes. Fix any two
representatives $P,Q$ of a pair of such classes. Whenever
$P$ and $Q+v$ realize a cut at this level, Lemma~\ref{lem:locate-shores}
gives
\[
 \|q(P)-q(Q)-v\|_\infty^2
 \ll n^\zeta D'_b(U)\ll n^{\zeta+(j+1)\delta}.
\]
Thus there are
$O(n^{\zeta+(j+1)\delta})$ possible lattice translations
$v$. Each determines the union and the positioned ordered cut,
up to common translation. Since each cut receives at most
$n^{-j\delta}$, the load of this pair at level $j$ is
$O(n^{\zeta+\delta})$.

\emph{Long active paths.}
Otherwise select one oriented path active at $8b$ with
$m>n^\zeta$ blocks, deterministically on the translation
class. For instance, translate the lexicographically first
cell to the origin and use a fixed ordering of paths in
this representative. Give the pair $([P_i],[Q_i])$ weight
\[
 \frac{r_{P_i}(z_i)r_{Q_i}(z_i)}
 {\sum_{\ell=1}^{m-1}r_{P_\ell}(z_\ell)r_{Q_\ell}(z_\ell)} .
\]
Here $[P]$ denotes the translation class of $P$. The denominator
is $\gg_\eta n^{-\zeta}$ by Lemma~\ref{lem:active-joint},
since $\xi=8b/n\ge64^{-J}$ and
$(1+a)\zeta-a=-\zeta$.

Fix an ordered pair of representatives $P,Q$. Two independent
sites drawn from $r_P,r_Q$ determine a unique relative translation
by making the sites coincide. They thus determine the union
and the shared cell. Its chosen path contains the cell at most
once. Consequently, distinct occurrences charged to this pair
correspond to disjoint events in the product distribution.
Their unnormalized weights sum to at most one. Dividing by the
lower bound on the denominator gives load $O_\eta(n^\zeta)$.

\emph{The convolution.}
There are only $J$ levels. The short-path cuts have total
area $n$, while the long-path cuts have total area $n+1$.
Both pieces have area at least $64^{-J}n$ in either case.
Summing the loads and allowing a factor of two for the order
of the pieces gives
\[
 B_n\ll_\eta n^{\zeta+\delta}
 \sum_{s=0}^1\ \sum_{64^{-J}n\le k\le(n+s)/2} B_kB_{n+s-k}.
\]
Theorem~\ref{thm:boundary-ratios} gives $B_{h+1}\ll B_h$.
For $s=1$ and $k\le n/2$ apply this to the second factor.
The only other possibility is odd $n$ with $k=(n+1)/2$,
when $B_k^2\ll B_{k-1}B_k$. Taking $c=64^{-J}/2$ absorbs
this term as well. This proves \eqref{eq:window-convolution}.

\emph{Mass on every scale.}
Put $w_k=k^\eta B_kR^k$. Both child sizes in the convolution
are at least $cn$, so $k^\eta(n-k)^\eta\gg_\eta n^{2\eta}$.
It follows that, for some $C=C_\eta>0$ and all large $n$,
\[
 w_n\le C\sum_{cn\le k\le n/2} w_kw_{n-k}.
\]
Fix a sufficiently large integer $N$, write
$F_N(z)=\sum_{cN\le k\le N}w_kz^k$, and take the formal series
with zero constant term satisfying
\[
 X=F_N+CX^2,\qquad
 X(z)=\frac{1-\sqrt{1-4CF_N(z)}}{2C}.
\]
Its coefficients are nonnegative and dominate $w_k$ for all
$k\ge cN$. This holds up to $N$ by the initial polynomial, and
then by induction since both children of any $k>N$ exceed $cN$.

If $4CF_N(1)<1$, there is an $r>1$ with $4CF_N(r)<1$.
The series $X$ is then analytic on $|z|<r$, contradicting
$w_k^{1/k}\to1$ by the growth limit. Therefore
\[
 N^\eta\sum_{cN\le k\le N}B_kR^k\ge F_N(1)\ge\frac1{4C},
\]
as required. Taking windows ending at successive powers of an
integer greater than $1/c$ gives disjoint windows and the
logarithmic lower bound on the partial sums of $w_k$.
\end{proof}

\subsection{What would imply divergence?}\label{sec:gap}

The issue in \eqref{eq:window-convolution} is the loss $n^\eta$.
Reducing it to a logarithm times a slowly growing factor would
force the normalized sum to diverge, even with a wider range
of piece sizes.

\begin{proposition}[A sufficient split estimate]\label{thm:mesoscopic-criterion}
Fix $p>0$, set $f(x)=x/\log^p(x+1)$ and write
$L(x)=\log x\,\log\log\log x$ for sufficiently large $x$.
If there is a constant $C>0$ such that for every sufficiently
large integer $n$,
\[
 B_n\le C L(n)\sum_{f(n)\le k\le n-f(n)} B_k B_{n-k},
\]
then $I(R)=1$.
\end{proposition}
\begin{proof}
The function $f$ is eventually increasing, and $L(k)/L(n)\to1$
uniformly for allowed $k$. Thus $w_n=L(n)u_n$ satisfies
$w_n\le 4C\sum w_k w_{n-k}$ over the indicated range for all
large $n$. For a large integer $N$, repeat the quadratic majorant
argument with $F_N(z)=\sum_{f(N)<k\le N} w_kz^k$ and
$X=F_N+4CX^2$. Both children of any $n>N$ exceed $f(N)$.
As $w_n^{1/n}\to1$, the series $X$ cannot have radius greater
than one. Hence $F_N(1)\ge1/(16C)$ and
\[
 \sum_{f(N)< k\le N}u_k\ge \frac1{16C L(N)}.
\]
For $K>p$ take $N_j=\lceil\exp(Kj\log(j+1))\rceil$. Then
$\log(N_j/N_{j-1})=K\log j+O(1)$ and
$\log\log(N_j+1)=\log j+\log\log j+O(1)$.
Thus $f(N_j)>N_{j-1}$ eventually. Since
$L(N_j)=O(j\log j\,\log\log j)$, the lower bounds on these
disjoint intervals have divergent sum.
\end{proof}

\paragraph{Why the power loss matters.}
Consider the scalar sequence $u_n=(n+1)^{-3/2}$ for $n\ge0$.
Its consecutive ratios tend to one at rate $O(1/n)$.
It satisfies both mass bounds and the convolution upper bound
of Theorem~\ref{thm:explicit-window}, since on $[n/4,n/2]$
the sum of products is of order $n^{-2}$. Yet its sum is finite.
It even has a nonnegative renewal kernel by Kaluza's sign
criterion \cite[Theorem~1.3]{BVV}. To see this directly, define
$q_n=u_n-\sum_{j=1}^{n-1}q_j u_{n-j}$ recursively. The ratios
$u_n/u_{n-1}$ increase, so if the preceding $q_j$ are nonnegative,
\[
 \sum_{j=1}^{n-1}q_j u_{n-j}
 \le\frac{u_n}{u_{n-1}}\sum_{j=1}^{n-1}q_j u_{n-1-j}=u_n
 \qquad(n\ge2).
\]
Since $q_1>0$, induction proves the assertion. Consequently the
kernel has mass $1-1/\sum_{n\ge0}u_n<1$. This example concerns
the scalar inequalities alone. A proof of divergence for
benzenoids must use further information about the counts.

\clearpage
\part{Exact enumeration}\label{part:enumeration}

\section{Adaptive separators}\label{sec:adaptive-frame-algorithm}

Part~I bounded how often the same shape could arise from a join.
For exact enumeration we need every shape to contribute one.
We first remove the multiplicity of translations. Then we give
each placement a unique sequence of cuts. The algorithm must sum
over placements without seeing any one of them in full. We will
choose each cut using only counts in rectangles. These counts add
across the cut, so its two sides can certify the choice together.

\subsection{Translation and separation}

For integers $w,\ell\ge0$, let $A_n(w,\ell)$ count connected hole-free
$n$-cell subsets of
$\{0,\ldots,w-1\}\times\{0,\ldots,\ell-1\}$ in axial coordinates,
with their actual positions retained. Set $A_n(w,0)=A_n(0,\ell)=0$.
\begin{lemma}[Translation removal]\label{thm:box}
For every $H\ge1$ and $1\le n\le H$,
\[
 B_n=A_n(H,H)-2A_n(H,H-1)+A_n(H-1,H-1).
\]
\end{lemma}
\begin{proof}
A connected $n$-cell shape has each axial coordinate range at most $n-1$,
by paths in a spanning tree. If its bounding box has dimensions $s,t$,
its number of translates in the rectangle is
$(w-s+1)_+(\ell-t+1)_+$. The mixed difference at $(H,H)$ is one for
every $s,t\le H$. Finally coordinate interchange is a lattice symmetry, so
$A_n(H-1,H)=A_n(H,H-1)$.
\end{proof}

Each of these three rectangles serves in turn as the \emph{host}.
During the recursion the \emph{free domain} consists of sites whose
occupancy is still undecided in the current subproblem. Its
\emph{free mass} $n$ counts the sites to be occupied there.
The domain may have holes or several components. Extend its
mass by zero everywhere else.

For a rectangle $T$ in axial coordinates let $T_i$ be its
enlargement by $i$ sites in each direction, with $T_0=T$.
A \emph{frame} $T_i\setminus T_{i-1}$, $i\ge1$, separates
the two \emph{strict sides}, $T_{i-1}$ and the exterior of $T_i$.
No lattice edge joins the strict sides, since an axial step changes
each coordinate by at most one. After assigning the free sites of
the frame, the two child domains are the intersections of the
free domain with these sides.

The frame has $s$ sites, counted before clipping to the free domain.
Its \emph{mask} specifies which $k$ of them are newly occupied.
The other free sites on the frame become vacant.

\subsection{The cost of a cut}

The logarithmic saving over \cite{Zbarsky} comes from choosing
the scale of the cut. For free mass $n$ we find a rectangular
annulus with short inner side $L$ containing
$(1/4+o(1))L$ disjoint concentric frames. Each has at most $7L$
sites and the frames together contain at most $n/3$ occupied
free sites. Thus some frame has $k=O(n/L)$ and hence $sk=O(n)$,
independently of $L$. Its mask costs only $O(\sqrt n)$ bits,
since for $k>0$
\[
 \log\binom sk\le k\log(es/k)=O(\sqrt{sk})
\]
by boundedness of $\sqrt u\log(e/u)$ on $0<u\le1$.
Both strict sides have mass at most $2n/3$, so the costs sum
geometrically along a recursion path. For an explicit constant
we compare $\sqrt{sk}$ with the decrease in the square root
of the mass at each cut.

The square of the constant below is a ratio. Its numerator $58/9$
is the integral of a convenient upper bound for the cost of an
unbalanced split. Its denominator $\log(7/5)/8$ is the limiting
sum of reciprocal frame lengths over the available radii.

\begin{lemma}[Choice of frame]\label{lem:signed-balance}
Suppose a rectangle of side lengths $O(H)$ contains free mass
$n\le H$, where $n$ exceeds a sufficiently large absolute constant.
There is a deterministic choice of a rectangular frame using
$O(\log^2(H+1))$ counts of free mass in rectangles. Let $s$ be
its full number of sites, $k$ the free mass on it and $m$ the
larger free mass on the two strict sides. Then
\begin{equation}\label{eq:signed-frame-decrease}
 m\le 2n/3,\qquad
 \sqrt{sk}\le
 \left(\sqrt{\frac{8\cdot58}{9\log(7/5)}}+o(1)\right)
             (\sqrt n-\sqrt m).
\end{equation}
The error is uniform as $n$ tends to infinity. The tests can be
performed on proposed counts in polynomial time in $H$ and with
$\log^{O(1)}(H+1)$ bits, with the same bound on all accepted
proposals, including those subsequently found unrealizable.
\end{lemma}

\begin{proof}
\emph{Finding a range of balanced frames.}
Start with a rectangle containing the host, with even short side
$L=O(H)$ and long side $3L/2$. As the rectangle shrinks we
maintain free mass at least $n/3$ inside it. Put
$\tau_n=\lceil\log_2(n+1)\rceil$ and
$J=\lfloor(1/4-1/\tau_n)L\rfloor$.  If padding by $J$ sites
on every side has mass above $2n/3$, cover the padded rectangle
by two rectangles of the same aspect ratio, with axes exchanged
and short side $L'$ the least even integer at least
$(1-1/\tau_n)L$. Indeed $2L'\ge3L/2+2J$ and
$3L'/2\ge L+2J$. Align them at the two ends of the old long
axis and at the lower end of the other axis. Descend to the
first with mass at least $n/3$. All tests use only free mass.
Since $3L^2/2\ge n/3$, the rounding is absorbed for large $n$,
so $L'\le (1-1/(2\tau_n))L$. Thus the descent takes $O(\log^2(H+1))$ steps. Coordinates have polynomial
range. Record the chosen path and test it by additive rectangle
counts of free mass. The rectangles may
extend outside the host. Include the tests of the first rectangle
of a cover even if it is the second that is chosen.

\emph{Choosing a radius.}
At a successful stop put $x_i$ equal to the fraction of free mass
in the rectangle padded by $i$, $0\le i\le J$. These fractions
lie in $[1/3,2/3]$. Frame $i\ge1$ has
$s_i=5L+8i-4$ sites before clipping and
$k_i=n(x_i-x_{i-1})$ selected sites. Write
\[
 u(t)=\min(t,1-t),\qquad
 g(t)=4/u(t)^2-8+8u(t).
\]
Since $(1+\sqrt{1-u})^2\le4-2u$ and $2/u\ge8-8u$,
\[
 g(t)\ge (1-\sqrt{\max(t,1-t)})^{-2},
 \qquad \int_{1/3}^{2/3}g(t)\,dt=58/9 .
\]
The integrand compensates for the factor $(\sqrt n-\sqrt m)^{-2}$
below. For an interval of radii $[i,j]$ compare the integral with
the sum of reciprocal frame lengths. To keep the arithmetic short
use $d_i=\lfloor H^6/s_i\rfloor/H^6$ and form the ratio
\[
  \frac{\int_{x_{i-1}}^{x_j}g(t)\,dt}{\sum_{a=i}^j d_a}.
\]
Start with $[1,J]$, bisect, and keep the half with smaller ratio,
taking the first on equality. Repeat down to a single radius. Both
numerator and denominator add over adjacent intervals, so the
selected ratio never increases. Only the endpoint masses must
be queried. The initial denominator $D_J=\sum_{i=1}^J d_i$ is
$\log(7/5)/8+o(1)$ as $n$ grows, uniformly in the initial host,
since
\[
 \sum_{i=1}^J\frac{1}{5L+8i-4}
   =\frac18\log\frac{5L+8J}{5L}+O(1/L).
\]
Here $L$ tends to infinity at least as fast as a constant times
$\sqrt n$. The rounding error in each weight is relatively
$O(H^{-5})$ since $s_i=O(H)$. For the integrals split at $1/2$
and use the primitive $-4/u-8u+4u^2$ in $u$, reversing limits
on the decreasing branch. Each ratio is therefore rational with
$O(\log(H+1))$ bits.

\emph{The decrease in mass.} For the selected radius let
$m=n\max(x_{i-1},1-x_i)$, the larger strict child mass.
Every $t$ in its mass interval has $\max(t,1-t)\ge m/n$.
The ratio test gives
\[
 \frac{k_i}{(\sqrt n-\sqrt m)^2}
 \le \int_{x_{i-1}}^{x_i}g(t)\,dt
 \le \frac{58}{9}\frac{d_i}{D_J}.
\]
Multiplying by $s_i$ and using $s_i d_i\le1$ gives
\[
 \sqrt{s_i k_i}\le
 \left(\sqrt{\frac{8\cdot58}{9\log(7/5)}}+o(1)\right)
             (\sqrt n-\sqrt m),\qquad m\le 2n/3.
\]
The case $k_i=0$ is included.

\emph{Checking the queries.} Before any recursive call, check the
size and mass bounds in the descent, the monotonicity and range
of all queried padded masses, and every bisection choice.
In particular one can check the last integral upper bound directly
with rational arithmetic. The $O(\log^2(H+1))$ proposed counts
each take $O(\log(H+1))$ bits.
\end{proof}

\subsection{How to certify the choice}

At each call we enumerate possible answers to the rectangle queries.
Each answer becomes an equality to be verified, called a
\emph{monitor}. For example, if a rectangle must contain $q$
occupied free sites and the mask supplies $j$ of them, enumerate
all pairs of nonnegative child counts adding to $q-j$. Pass the
corresponding equality to each child. Apply the same rule to the
total mass and check the child masses against the two padded
rectangle counts defining the frame. A leaf checks all remaining
equalities directly.

By additivity, any placement satisfying the leaf tests realizes
every proposed answer. Conversely its answers determine a unique
descent and bisection, and each monitor has a unique split.
Thus summing over accepted choices counts each placement once.
The size bounds in Lemma~\ref{lem:signed-balance} apply even
while we test choices that will eventually fail.

\section{Counting decorated sites with local weights}\label{sec:local-sums}

A separator controls which sites can interact. We first use it
when each interaction depends on a clique, that is, a set of
pairwise adjacent sites. On the triangular lattice these are
single sites, edges and elementary triangles. The local weights
may have either sign. This lets us cancel unwanted components
in Section~\ref{sec:perimeter-enumeration}.

Write $\ell=\lceil\log_2(H+2)\rceil$. Use a host in a box of
side lengths $O(H)$ in axial coordinates, with the origin of
coordinates chosen so that each index takes $O(\ell)$ bits.
A site is either vacant, in a unique state, or occupied in one
of $a$ states for a fixed $a\ge1$. For a placement $\sigma$ let
$|\sigma|$ count the occupied sites. Assign each clique $C$ an
integer weight $w_C$ and a vector $t_C$ of a fixed number of
integer contributions, both functions of $\sigma|_C$. Missing
weights and contributions default to one and zero, respectively.

\begin{theorem}[Enumeration with local weights]\label{thm:local-clique-stream}
Suppose every contribution has a known polynomial bound in $H$
on its absolute value. Assume that host membership, contributions
and weights modulo any $O(\ell)$-bit positive integer can be
computed from the coordinates and local states in polynomial
time and $\ell^{O(1)}$ working bits. For prescribed totals $T$
with $O(\ell)$ bits per coordinate put
\[
 Z(T)=\sum_{\substack{|\sigma|\le H\\\sum_C t_C(\sigma|_C)=T}}
                  \prod_C w_C(\sigma|_C).
\]
If $0\le Z(T)<2^{cH}$ for a known fixed positive integer $c$,
then a deterministic algorithm emits $Z(T)$ in binary using
$\exp(O(\sqrt H))$ bit operations and $O(\sqrt H)$ working
bits. The same holds with any specified mass at most $H$.
\end{theorem}

\subsection{The sum modulo one integer}

Fix a modulus of $O(\ell)$ bits. We give the recursion, prove
its correctness and bound its cost before reconstructing the
integer. There are $O(H^2)$ cliques since the degree is bounded.
Consequently a known polynomial $P(H)$ bounds each coordinate
of the sum over \emph{any} subfamily, including contributions
of either sign. We restrict every statistic request to this range.

\paragraph{What a call returns.}
The data of a call are a free domain $U$, its required mass $n$,
a list $\mathcal M$ of rectangle monitors and a statistic vector
$T'$. The path to the call fixes the states of the earlier
frames. The call owns exactly the cliques meeting $U$ whose
remaining sites, if any, were fixed on that path. It returns
the sum over assignments to $U$ of mass $n$ satisfying
$\mathcal M$ and giving total $T'$ on the owned cliques, weighted
by the product on those cliques. At the root $U$ is the host,
$\mathcal M$ is empty and $T'=T$. Sum the root answers over
the allowed masses modulo the same integer.

\paragraph{One step.}
Below the constant threshold of Lemma~\ref{lem:signed-balance}
enumerate the occupied sites and their states directly, taking
every other free site vacant. Check all monitors and evaluate
every owned clique, including cliques with only vacant sites.
This rule also covers mass zero.

Otherwise enumerate the possible sequences of answers to the
rectangle queries in Section~\ref{sec:adaptive-frame-algorithm}.
Test the descent and bisection and add all queried equalities
to $\mathcal M$. Each accepted sequence fixes a frame and its
mass $k$. Enumerate the $k$ new occupied positions on the frame
and their decorations. Reject any position outside $U$.
Every remaining free frame site is now vacant.

Denote the two strict child domains by $U_1,U_2$. Any owned
clique with sites still free meets exactly one of these domains,
since two sites on opposite strict sides cannot be adjacent.
It passes to that child. All other owned cliques are evaluated
now. Write $W_0,T_0$ for their weight product and contribution
sum. In particular a clique straddling a child and the frame
is evaluated later, with its frame states fixed.

For a monitor $(R,b)$ let $j_R$ count the new occupied sites
in $R$. Choose nonnegative child counts summing to $b-j_R$
and include the two corresponding monitors in the child lists.
A negative remainder rejects the choice. The two masses $n_i$
must agree with the two defining padded counts and sum to $n-k$.
Finally split $T'-T_0=T_1+T_2$ in the allowed signed ranges.
For the choices just described the recurrence is
\begin{equation}\label{eq:local-sum}
 Z_U(n,\mathcal M,T')=
 \sum W_0\,Z_{U_1}(n_1,\mathcal M_1,T_1)
           Z_{U_2}(n_2,\mathcal M_2,T_2).
\end{equation}

\paragraph{Why the product counts each placement once.}
Fix a placement contributing to the call. Its rectangle answers
give exactly one frame by the tie rules, its restriction to the
frame fixes its decorated mask, and its restrictions to the
children determine all splits. Conversely, combine assignments
from the two children with their common frame. Their monitor
equalities recover every proposed query answer by addition.
Thus the frame selected from the combined placement is precisely
the one used in the term. The clique partition makes both the
weight product and the statistic sum exact. This bijection
proves \eqref{eq:local-sum} by induction, including for weights
that cancel after summation.

\subsection{Cost and access to earlier choices}\label{sec:local-stack}

Each answer path uses $O(\ell^2)$ rectangle queries. Their
coordinates and totals take $O(\ell)$ bits apiece. Depth is
$O(\ell)$ by $m\le 2n/3$, so all accumulated monitors and
their proposed splits take $\ell^{O(1)}$ bits per level.
The statistic splits take $O(\ell)$ further bits. These loops
give at most $\exp(\ell^{O(1)})$ choices at a node, aside from
the decorated mask. For $k>0$ its logarithmic cost is at most
\[
 \log\binom sk+k\log a
 \le k\log(eas/k)=O_a(\sqrt{sk}),
\]
since $\sqrt u\log(ea/u)$ is bounded on $0<u\le1$. For $k=0$
there is one mask. Lemma~\ref{lem:signed-balance} bounds this
cost by $O_a(\sqrt n-\sqrt m)$ even for accepted proposals
that later fail.

Store the mask by its rank among all $k$-subsets of $s$ positions,
even if some positions are unavailable. The preceding estimate and \eqref{eq:signed-frame-decrease} imply
\[
 \log\binom sk=O(1+\sqrt{sk})=O(\sqrt n),
 \qquad k\le\sqrt{sk}=O(\sqrt n).
\]
In enumerating masks of the full frame, reject any meeting an
unavailable site. No dense bit string need be materialized.
To recover any entry, decode from the beginning with a residual
rank. At $t$ remaining positions and $j$ ones, the number of
continuations starting with zero is $\binom{t-1}j$. Compare with
the rank, and subtract this number on choosing one. Compute
binomials by successive multiplicative updates using the smaller
of the two complementary indices. All relevant counts are bounded
by the original number of masks, with an additional $O(\ell)$
bits for the product before an exact division. Use a single shared
$O(\sqrt H+\ell)$-bit buffer when querying any ancestor.

Store the $k$ decoration indices in order. To read any site,
test the successive strict sides until it is fixed by a frame
or reaches the current free domain. This also decides clique
ownership by inspecting at most three sites. Earlier entries
are read one at a time, so one unranking buffer suffices.
We can therefore enumerate the cliques by coordinate scans,
with polynomial work per scan. Evaluate the two children in
succession and keep only a residue for the accumulator and
another for the first answer. A level uses
$O_a(\sqrt n+\ell^{O(1)})$ bits. Geometric decrease of mass
bounds the whole stack, including the shared buffer, by
$O_a(\sqrt H)$.

For time, bound the sum of the two child costs by twice the
larger cost. Consequently a path contributes at most the sum
of its logarithmic mask costs plus $\ell^{O(1)}$ to the
logarithm of the running time. Indeed the remaining work per
choice is polynomial, including the direct leaf enumeration
at bounded mass. The next mass is at most $m$, so the differences
$\sqrt n-\sqrt m$ telescope to at most $\sqrt H$. This proves
the modular time bound $\exp(O_a(\sqrt H))$.

\subsection{Streaming the exact output}

Even a single count may need more than the available working
space. We will request one residue at a time and recompute
bits of the reconstruction as needed.

\begin{lemma}[Reconstruction from small moduli]\label{lem:residue-output}
Let $X$ be an integer with $0\le X<2^{cH}$ for a fixed positive
integer $c$. Given a procedure to compute its residue modulo any
positive integer at most $2(c+2)(H+1)$, one can emit $X$ in binary
using $O(\ell^2)$ further bits and $\exp(O(\ell^2))$ bit operations
and residue calls outside the procedure. Only one residue call
is live at a time. The same bounds allow exact division of $X$
by a given positive integer of $O(\ell)$ bits.
\end{lemma}
\begin{proof}
Put $m=2(c+2)(H+1)$ and enumerate the maximal prime powers $q\le m$,
one for each prime up to $m$, by trial division. Their product
$D$ is the least common multiple of $1,\ldots,m$. Every
$\binom mj$ divides $D$, since each prime-power level in the
factorial valuation contributes either zero or one. Hence
$D\ge2^m/(m+1)>2^{cH}$. For residues $r_q$ and $D_q=D/q$ put
\[
 S=\sum_q (r_q D_q^{-1}\bmod q)D_q,
\]
taking least nonnegative residues and inverses modulo $q$.
Each summand lies in $[0,D)$, and $S\equiv X\pmod D$. Thus
$X=S-aD$ for the unique $0\le a<m$ satisfying
$aD\le S<(a+1)D$. The small multiplier of $D_q$ can be obtained
by multiplying the other prime powers modulo $q$ and finding the
inverse by trial.

To avoid storing $D$ or $S$, query bits of products by a balanced
tree of multiplications. To recover bit $j$ at one multiplication,
recompute columns from the low end through $j$, querying the
factor bits needed in each column and keeping the carry. The
lengths of all products are polynomial in $H$, as are the numbers
of terms per column. Hence the carry and indices use $O(\ell)$
bits per level. Depth $O(\ell)$ gives $O(\ell^2)$ counter bits
and $\exp(O(\ell^2))$ queries at leaves. Use the same column
method for sums and subtraction, and compare by querying bits
from the high end. Try the possible $a$ in turn. Repeating the
subtraction for each required position emits the bits in descending
order, dropping leading zeros and emitting one zero if necessary.
For division feed these bits to binary long division, keeping only
the remainder and suppressing leading zeros as before. This works
even if the divisor shares a prime factor with $D$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:local-clique-stream}]
Supply the modular recursion \eqref{eq:local-sum} to
Lemma~\ref{lem:residue-output}. The reconstruction adds
$O(\ell^2)$ bits and multiplies the time by at most
$\exp(O(\ell^2))$. Only the resulting integer $Z(T)$ requires
a magnitude bound. No child value is reconstructed.
\end{proof}

\paragraph{A check of the selection rule.}
Take $H=n=128$ and the box
$\{0,\ldots,191\}\times\{0,\ldots,127\}$.
Occupy $(x,64)$ for $32\le x\le159$. The initial padding is
$16$. Taking the left rectangle first, the cover gives
$112\times168$ rectangles with $64$ sites each. The chosen one
has lower left corner $(-16,-16)$, so its padding limit is
$14$ and the padded masses are $64+i$ for $0\le i\le14$.
The single-radius ratios increase since $g$ increases to the
right of $1/2$ and $d_i$ is nonincreasing. Bisection therefore
chooses radius one. The mask consists of $(96,64)$ and the
two strict masses are $64$ and $63$. For the rectangle padded
by $j$ with $1\le j\le14$, the monitor splits as
$64+j=64+1+(j-1)$, including the frame contribution.
In general bisection compares averages and need not find
the smallest individual ratio.

\section{Walks and polygons by length and area}\label{sec:perimeter-enumeration}

\subsection{Honeycomb polygons}

Let $B_{h,p}$ count translation classes of area $h$ and perimeter $p$,
where perimeter counts exposed edges. Thus $B_h=\sum_p B_{h,p}$.
A straight chain of $h$ cells has perimeter $4h+2$, while a regular
hexagonal patch with $r$ cells along each side has $1+3r(r-1)$
cells and perimeter $6(2r-1)$. In the second example the boundary
has only order $\sqrt h$ vertices. Using these vertices as the
mass in our recursion saves a further square root in the exponent.
The challenge is to enforce one simple cycle and recover the area
of its filling using only local data. We do this by weighting turns
and adding signed areas along the edges.

\begin{theorem}[Perimeter-sensitive signed evaluation]
\label{thm:perimeter-stream}
For an integer $L\ge6$ the full table of counts $B_{h,p}$ with
$1\le p\le L$ and $1\le h\le L^2$ (all larger areas give zero)
can be emitted in binary using $O(\sqrt L)$ working bits and at most
$\exp((25+o(1))\sqrt L)$ bit operations. In particular, for fixed
$c>0$ the whole sector $h\le H$, $p\le c\sqrt H$ takes
$\exp(O(H^{1/4}))$ bit operations and $O(H^{1/4})$ working bits.
\end{theorem}
\begin{proof}
\emph{One rooted cycle from local signs.}
Odd perimeters give zero by bipartiteness.
A connected hole-free patch has a single simple boundary cycle.
Indeed, at every honeycomb vertex the boundary has degree zero or
two. Distinct occupied components have disjoint boundary vertices
because any two faces incident to a vertex share an edge. Each
component has an outer boundary, and a bounded complementary
component forces a further boundary. Conversely a simple cycle
encloses a unique filling by hexagons. Its interior is connected,
and paths between interior face centres can be perturbed away from
vertices, proving connectivity by shared edges. Filling the whole
interior leaves no hole.

Number the six headings counterclockwise from $0$ to $5$. A turn
changes the heading by one step modulo six. Write $t=1$ for the
turn $5\to0$, $t=-1$ for $0\to5$, and $t=0$ otherwise. On a
directed simple cycle the sum of $t$ is the total turn divided by
$2\pi$, hence $1$ or $-1$. Indeed the ordinary integer changes of
heading telescope, leaving just the signed crossings of the cut.

Fix a vertex $o$ in one bipartite class $A$ of the honeycomb.
On a finite host, leave each edge empty or direct it in one of
two species, plus and minus. Require the root $o$ to
be used with species plus. A plus turn has weight one and a minus
turn weight $(-1)^t$ for signed heading-cut crossing $t$.
At every vertex require either zero edges or one incoming and
one outgoing edge of a common species on distinct edges.
These choices produce disjoint directed simple cycles.
For fixed directed geometry the two choices cancel on every
unrooted cycle, since its total turn is $\pm1$ in revolutions.
The species can be summed independently even for nested cycles.
This cancellation preserves both signed area and length.

\emph{Area and multiplicity.}
Use the integer coordinates for which an axial cell centre is
$(3x,2y+x)$ and the six vertex offsets are
$(\pm2,0),(\pm1,\pm1)$. The outgoing vectors at one bipartite
class are $(2,0),(-1,1),(-1,-1)$, up to simultaneous reversal.
The differences generate the triangular lattice of that class.
At each $A$ site store an empty tile or one of twelve ordered
pairs of distinct incident edges with species. Each opposite
vertex now tests just three such tiles on an elementary triangle,
and supplies its own turn sign. Assign the determinant $\det(u,v)$
of each directed edge $u\to v$ to its $A$ endpoint, taking $o$ as
origin. The sum around one counterclockwise hexagon is $12$.
Summing over a filling cancels internal edges, so a surviving
counterclockwise cycle has determinant sum $12h$.
For $p=2n$ the count at positive sum $12h$ and $n$ nonempty tiles
is $n$ times the desired integer, since translation can place
any of the $n$ vertices of class $A$ at the root and positive area
selects one orientation. The placements are distinct since the
finite patch has no translation period. All surviving cycles fit in the axial box
$[-L,L]^2$ of class $A$ about the root, since successive visits to
that class are lattice neighbours. Other cycles in this finite
host still cancel. Include all edges incident to these $A$ sites,
treating every missing tile as empty. Thus, writing $S(n,d)$ for
the signed sum with $n$ nonempty tiles and determinant sum $d$,
\begin{equation}\label{eq:perimeter-root}
                 S(n,12h)=n B_{h,2n}\qquad(h\ge1,\ 2n\le L).
\end{equation}
Each determinant is $O(L)$ by the coordinate bound and bounded
edge length. Hence all partial sums for at most $L$ used edges are
$O(L^2)$ even before cancellation. For a surviving cycle, each
endpoint lies within $2L$ horizontally and $L$ vertically of $o$.
Hence $|\det(u,v)|=|\det(u,v-u)|\le4L$ and $12h\le4L^2$.

\emph{Evaluation of the decorated frames.}
For each mass $1\le n\le L/2$ and positive determinant sum $12h$
request one scalar as in \eqref{eq:perimeter-root}. Apply
Theorem~\ref{thm:local-clique-stream} with free mass counting
nonempty tiles. For each cut, assign the new frame sites and charge
each tile's determinants at assignment. Evaluate each clique factor
as soon as its last site is fixed. Before that step its free sites
belong to a unique child, since a clique cannot meet both strict
sides of a frame. Thus after fixing the frame and the rectangle
totals the two child sums multiply, with the determinant sum split
additively. The constraint at $o$ is a one-site test.

For the explicit time bound consider a frame of length $s$ with
$k$ new nonempty tiles. Put $u=k/s$ and
$D=\sqrt{4\log^2 2+\log^2 12}$, using natural logarithms. Then
\[
 \log\left(\binom sk12^k\right)
 \le s\bigl(2(\log 2)\sqrt{u(1-u)}+u\log 12\bigr)
 \le D\sqrt{sk}.
\]
Indeed the binomial theorem gives $\log\binom sk\le s\mathcal H(u)$ for
$\mathcal H(u)=-u\log u-(1-u)\log(1-u)$. By symmetry take $0<u\le1/2$
and put $v=u/(1-u)$. The ratio $\mathcal H(u)/\sqrt{u(1-u)}$ increases
up to $2\log 2$, since its derivative in $v$ has the sign of
$-v\log v-(1-v)\log(1+v)\ge v(1-v)-(1-v)v=0$.
The endpoints follow by continuity and the last bound by
Cauchy--Schwarz.

At a node of free mass $b$ with larger strict child mass $m$,
Lemma~\ref{lem:signed-balance} gives
\[
 \sqrt{sk}\le
 \left(\sqrt{\frac{8\cdot58}{9\log(7/5)}}+o(1)\right)
       (\sqrt b-\sqrt m),\qquad m\le 2b/3.
\]
The extra determinant total has only polynomially many values.
As in Section~\ref{sec:local-stack}, all choices besides the
decorated frame and the two recursive calls cost
$\exp(\log^{O(1)}(L+1))$ per level. At bounded free mass enumerate
the remaining nonempty tiles directly. Along any branch the charges
telescope, with the errors summing to $o(\sqrt L)$ by geometric
decay. Since $n\le L/2$, the coefficient of $\sqrt L$ in the
logarithmic cost is at most
\[
             D\sqrt{\frac{4\cdot58}{9\log(7/5)}}<25.
\]
For the strict numerical inequality use $\log(7/5)>109/324$
from the first two terms of $2\operatorname{arctanh}(1/6)$,
and $\log 2<.694$, $\log12<2.485$ by summing the exponential
series through degree twelve at each upper endpoint.
The subset rank and the $k$ decorations take $O(\sqrt{sk})$ bits.
Geometric decay also bounds the full stack by $O(\sqrt L)$ bits.

The final rooted count is nonnegative and at most $3^L$, by
encoding the surviving walk from $o$ by successive edge choices.
Use Lemma~\ref{lem:residue-output} to reconstruct it with a linear
bit bound and divide exactly by $n$ on the output stream. Division
takes place after reconstruction, so the moduli need not be
coprime to $n$. The polynomial number of outputs preserves the
time bound. Limiting the requested indices to $h\le H$ and taking
$L=\lfloor c\sqrt H\rfloor$ proves the sector estimate.
\end{proof}

\paragraph{Range of the area refinement.}
A connected set of $h$ cells has at least $h-1$ internal adjacencies.
Each removes two exposed edges, so $p\le4h+2$. Taking $L=4H+2$
therefore gives the full area--perimeter table through area $H$.
The fourth-root bound applies only to the smaller perimeter sector.

\subsection{Walks and polygons on the square lattice}

\begin{theorem}[Square lattice]\label{thm:square-grid}
Through length $L$, one can emit in binary the numbers of
self-avoiding walks from the origin by length and of simple
square-lattice polygons up to translation by length and enclosed
area. The deterministic cost is $\exp(O(\sqrt L))$ bit operations
and $O(\sqrt L)$ working bits. Rotations and reflections are
identified only when they give translates in the polygon count.
\end{theorem}
\begin{proof}
Use the integer box $[-L,L]^2$ in the axial coordinates of
Theorem~\ref{thm:local-clique-stream}. Keep only the two coordinate
directions for the square grid. The extra diagonal adjacencies
of the triangular host impose no condition. All headings and
areas below refer to the ordinary square embedding.

An occupied site specifies two distinct incident edges, one
incoming and one outgoing, and a common species, plus or minus.
This gives $4\cdot3\cdot2=24$ states. At each grid edge the two
ends must agree on absence or on direction and species. Forbid
edges leaving the box. Adjacent occupied sites need not use the
edge between them. The components are directed simple cycles,
since unit grid edges can intersect only at common endpoints.

Number the headings counterclockwise from $0$ to $3$. Give
minus sites weight $-1$ on turns $3\to0$ and $0\to3$, and give
all other sites weight one. Straight passages are allowed.
As in Theorem~\ref{thm:perimeter-stream}, the signed number
of crossings of the heading cut is $\pm1$ on each cycle.
Thus the product for the minus species is $-1$. Force the
origin to be occupied with species plus. Summing the two species
on any other cycle cancels its contribution, including when
cycles are nested.

For length $p$ prescribe $p$ occupied sites. For area $h$ prescribe
$\sum_{v\to w}\det(v,w)=2h$, summing over outgoing edges. Both
statistics are independent of species. By the signed area formula
the surviving polygon is oriented counterclockwise. Each translation
class contributes exactly $p$ times, once for each vertex placed
at the origin. These translates are distinct because a finite
nonempty set has no nonzero period. They fit in the box by the
length bound, and the coordinate spans give $h\le L^2$.

For walks of length $n\ge1$ replace the origin state by a single
outgoing plus edge. Allow a single incoming plus edge as an
additional state elsewhere and require exactly one such sink
by an additive count. Prescribe $n+1$ occupied sites and omit the
area constraint. Following the source gives a simple path to the
sink, since a first repeated vertex would violate the indegree
condition. Every remaining component is a cycle and cancels as
before. Each walk survives once. The empty walk contributes one.

All tests are on vertices or edges. Each determinant is $O(L)$,
so even partial sums are $O(L^2)$ on placements of mass at most
$L+1$. The surviving rooted counts are bounded by $4^L$ by
reading the successive steps. Apply Theorem~\ref{thm:local-clique-stream}
with $H=L+1$ and divide the rooted polygon count by $p$ after
reconstruction as in Lemma~\ref{lem:residue-output}. The polynomial
number of output indices preserves both bounds.
\end{proof}

\paragraph{A check on short walks.}
For lengths $1\le n\le4$ the large-mass choice of radius is
inapplicable. We checked \eqref{eq:local-sum} with a prescribed
family of cuts. In a box of width $w$ and height $r$ allow one
source and one sink anywhere, keeping both counts as statistics.
For current mass $b>0$, split at the column containing occupied
site number $\lceil b/2\rceil$ in column order. This cut is a
rectangular frame clipped to a single column. If the proposed
column has mass $k$ and the strip to its left has mass $b_1$,
require $b_1<\lceil b/2\rceil\le b_1+k$. Match directed edge
states along the column and on its two interfaces. A strip of
positive width and zero mass requires vacant boundary edges.
At width zero the two interfaces coincide, so their edge states
must agree.

Write $E_n(w,r)$ for the resulting sum at mass $n+1$, taking it
to be zero for nonpositive dimensions. Each directed walk of
bounding dimensions $i,j$ contributes
$(w-i+1)_+(r-j+1)_+$. Thus two backward differences in each
variable isolate walks of exact bounding dimensions $w,r$.
Each step increases at most one span by one. Summing over
$w+r\le n+2$ therefore recovers the walks from the origin,
giving $4,12,36,100$ in order. On a $3\times3$ box at mass six
a separate cycle can coexist with a path. For $0,1,2,3$ occupied
bottom-row sites, respectively, both the signed sum and direct
enumeration give $(16,20,64,28)$. Replacing all signs by one
gives $(32,36,144,44)$.

\section{Signed contraction and working space}\label{sec:signed-stream}

We now prove Theorem~\ref{thm:signed-stream}. A frame separates
the geometry, but the two sides can still be connected through it
in many ways. To sum over these possibilities we select a graph on
the occupied cells that is a tree precisely for a benzenoid.
Its incidence determinant lets us pass a single coefficient
request to each side.

Divide the frame into four disjoint straight lists, giving each
corner to the side that starts there in clockwise order. A
\emph{run} is a maximal consecutive string of newly occupied
sites in one list. The key saving is that a whole run contributes
only one pair of variables to the requests (Figure~\ref{fig:separator}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/separator.png}
\caption{A frame of $s=34$ sites separates two strict sides of free masses
$11$ and $9$. The mask records $k=6$ new occupied sites. Already
assigned sites contribute no free mass. The three consecutive
sites at the top form a single run and contract to one representative pair.}
\label{fig:separator}
\end{figure}

\paragraph{Why the cost telescopes.}
Recall that $n$ is the free mass, $m$ the larger child mass,
$s$ the full frame length and $k$ the number of new occupied
sites on it. For a fixed frame let $M(s,k)$ count all masks
of size $k$ on the full frame, together with
the allocations of the new variables to the two children.
Lemma~\ref{lem:signed-masks} and Lemma~\ref{lem:signed-balance}
will give
\[
 \log M(s,k)\le O(1)+\tfrac74\sqrt{sk}
 \le O(1)+(C+o(1))(\sqrt n-\sqrt m),
\]
where $C=\tfrac74\sqrt{8\cdot58/(9\log(7/5))}<22$.
The next free mass is at most $m$. Summing these differences
along any path costs at most $\sqrt H$. The proof below also
bounds the work for inherited variables and rectangle counts.
For space, we encode the current choice at each level and
recompute entries when needed, even during binary output.

\paragraph{The recursion.}
For each $h=1,\ldots,H$, emit $B_h$ in binary by
Lemma~\ref{lem:residue-output}. Whenever it requests a residue
modulo $d$, evaluate the three box counts in Lemma~\ref{thm:box}
in turn and return their mixed difference modulo $d$.
In each box sum over the first occupied site in row order.
Force that site by a singleton monitor and forbid earlier sites.
Start with mass $h$, all local tests and no inherited generators.
All arithmetic on coefficients is modulo $d$.

At mass $n$ below the leaf threshold, sum the signed products
of minors over the placements satisfying the monitors. Otherwise
each accepted sequence of rectangle answers in
Lemma~\ref{lem:signed-balance} determines a frame and adds its
monitors. For each compatible mask of mass $k$, set the priorities,
contract the runs and route the factors. Split $n-k$, the monitor
totals and the requested generators between the two children.
For each compatible split evaluate the children in succession
and add the product of their answers with the sorting sign in
\eqref{eq:signed-convolution}.

The monitors and substitutions belong to the current branch.
We recover them from the choices on the recursion stack. Each
ungrounded run adds a pair of generators to the request before
the split. We next explain how local tests produce these pairs.

\subsection{An incidence determinant from local tests}

Fix one of the rectangles in Lemma~\ref{thm:box} and an occupied
set $P$ of size $h\ge1$. Regard missing sites as vacant. In increasing
row order, reading each row from left to right, the predecessors of
$v=(x,y)$ are
\[
 w=(x-1,y),\qquad b=(x,y-1),\qquad e=(x+1,y-1).
\]
They induce the path $w,b,e$. Assign to every occupied centre $v$
one of two priorities, horizontal or vertical. The following table
gives the conditions for retaining an edge at that centre. A letter
denotes occupancy and a bar denotes vacancy.
\[
\begin{array}{c|ccc}
 &vw&vb&ve\\ \hline
 \text{horizontal}& w& b\bar w & e\bar b\\
 \text{vertical}&w\bar b& b& e\bar b
\end{array}
\]
Every test, including the centre and the two endpoints, uses only
a single edge or an elementary triangle. In particular its sites form
a clique. The horizontal priority retains every occupied horizontal
edge ending at $v$ from the west, and the vertical priority has the
corresponding property for the south.

Each rule keeps one edge per run of occupied predecessors. By
induction the retained graph on each prefix has the same components
as the original cell graph on that prefix. Indeed the consecutive
occupied sites of a run were already connected before inserting $v$.
Different runs may already be connected to each other, which causes
no problem for the component assertion. If there are $j$ runs, the
Euler increment at $v$ is $1-j$. To see this, one subtracts the
number of occupied predecessors and adds the number of adjacent
occupied pairs on their path, since each such pair closes a triangle.
This is the cell, edge and triangle formula for the Euler characteristic
of the union of closed hexagons. Consequently the number of retained
edges is $h-\chi(P)$. For a connected set $\chi(P)$ is one minus
the number of holes. We have proved that the retained graph is a tree
if and only if $P$ is connected and hole-free, independently of all
the priorities.

\paragraph{The tree indicator.}
Choose the first occupied site in the order above as the root $o$.
In the enumeration we sum over the possible roots, forbidding earlier
sites and requiring occupancy of $o$ by a count on the singleton
rectangle $\{o\}$. In the exterior algebra over the integers take two
generators $p_v,q_v$ at each occupied site other than $o$, and put
$p_o=q_o=0$. Distinct generators anticommute and each has square
zero. Order the generators by site, with $p_v$ immediately before
$q_v$. To every retained edge assign the factor
\[
             E_{uv}=(p_u-p_v)(q_u-q_v).
\]
These even factors commute. Reversing the orientation used to write
an edge changes neither the factor nor its weight. An inactive test
contributes the identity. Write $[M]F$ for the coefficient of an
ordered monomial $M$ in $F$. The identity we use is
\begin{equation}\label{eq:signed-tree-indicator}
 \left[\prod_{v\in P\setminus\{o\}}p_vq_v\right]
              \prod_{uv\text{ retained}}E_{uv}
    =\mathbf1_{\{P\text{ connected and hole-free}\}} .
\end{equation}
Indeed, by degree the coefficient is zero unless there are $h-1$
edges. Then group the first generators together and the second
generators together, both in the edge product and in the requested
monomial. The two permutations have identical signs. The coefficient
is the square of the determinant of the incidence matrix with the
root row deleted. A cycle makes its columns dependent. A forest
with $h-1$ edges is a tree, and removing nonroot leaves gives
determinant $\pm1$. The empty determinant gives one at $h=1$.
This proof is integral, so the resulting identities may be used
modulo any positive integer.

\subsection{Contraction and allocation of generators}

A call specifies a free domain, a free mass and the monitors of
Section~\ref{sec:adaptive-frame-algorithm}. It inherits some local
factors and some generator pairs. For each
allowed placement of the prescribed mass, the call takes the
coefficient of a specified monomial in those inherited generators
together with the full pairs of every newly occupied nonroot site
of the placement. It sums these coefficients over the placements
obeying the monitors. A generator omitted from the request must
have degree zero. At the top there are no inherited generators and
all tests are present. Include both priority alternatives as separate
tests, each inactive unless its centre has the corresponding priority.
This gives every test a fixed geometric support even before the
priority has been determined.

At an internal node use Lemma~\ref{lem:signed-balance} and the
monitor tests to choose a frame and assign its free sites.
Each placement determines the frame and the priorities independently
of the monomial requested.

\paragraph{One pair per run.}
Set the priority on each newly assigned site
to that of its straight list. In a direct leaf use either fixed priority.
A run of consecutive newly occupied sites of one list contains
every path edge as a mandatory factor, regardless of the free
cells on either side. Extract these factors now. Identify all
pairs along the run with one representative pair, zero for a run
containing the root. To verify the contraction, take successive differences
along the path and one representative as a unimodular basis for
each generator family. The path factors supply all difference
pairs, so every remaining occurrence of a difference vanishes.
The squared change-of-basis determinant is one. In particular
this operation also works in a coefficient request on older
generators, which are left unchanged. Choose the first site as
representative of an ungrounded run and order its pair at this site.
On a grounded run the differences alone give a unimodular basis,
as is seen by recovering every site from the zero pair at the root.

Distribute every remaining factor, even a fully specified one,
to a child according to its original test sites. A clique cannot
meet both strict sides of a frame. Send it to the strict side
it meets. For a test wholly on a straight part of the frame,
choose the side of increasing perpendicular coordinate, independent
of which side is the interior. Break corner ambiguities deterministically.
Only the child containing a free test site ever needs to determine
its occupancy or priority. A factor extracted along a run necessarily
reached this call, since its two endpoints were free until now.

\paragraph{Combining the two coefficients.}
Split the monitor totals and remaining mass as in
Section~\ref{sec:adaptive-frame-algorithm}. For each new run
request the full representative pair across the
two children, except for a run containing the root. Distribute every requested
generator to one child that can use it and give neither child
any generator outside the request. Multiply the two coefficients
with the sign of the permutation sorting the two monomials in
a common generator order. More explicitly, let $\mathcal R$ be the set
of requested inherited and representative generators. For the
coefficient functions $F_1,F_2$ of the two calls the contribution is
\begin{equation}\label{eq:signed-convolution}
 \sum_{A\sqcup B=\mathcal R}
 (-1)^{|\{(a,b)\in A\times B:a>b\}|}\,F_1(A)F_2(B),
\end{equation}
where a request for a generator absent from all possible factors
on that side gives zero. Extracted interior pairs have even
degree and give no extra sign. Sum over disjoint allocations and
compatible monitor totals. This is the exterior product coefficient
identity applied to the two \emph{population sums}. The frame
choice is tested on combined totals, and each placement chooses
its cuts uniquely. Conditional on the fixed ancestral choices
each child uses only its own free data.

For example, order two representative pairs as $p_1,q_1,p_2,q_2$.
Giving one whole pair to each child in this order gives sign $+1$.
Giving both $p$'s to the first child puts $p_2$ before $q_1$, so
\[
 (p_1p_2)(q_1q_2)=-p_1q_1p_2q_2 .
\]
This illustrates the sorting sign alone. If these are the only
requests, the latter allocation contributes zero because each
edge supplies one generator of each kind. An ungrounded pair
has four possible allocations before such tests, since each
generator can go to either child.

\begin{lemma}[Routing inherited generators]\label{lem:inherited-routing}
At a cut of depth $d$, at most $O(d)$ inherited runs have
potential tests in both children. All other inherited requests
are forced or give zero. In particular the number of inherited
allocations at one cut is polynomial in $H$.
\end{lemma}
\begin{proof}
Keep the original clique of each test as its support, even
after its states have been fixed. The following invariant holds
along a path in the recursion. A surviving test that can use the
representative of an old run contains a site of that run in its
original support. At every earlier cut it was sent to the child
on the path by the geometric rule on that support. Indeed,
contraction substitutes the representative only at sites of its
own run, later contractions involve only newly assigned sites,
and extraction only deletes factors. In particular every other
site in such a test is within one step of the old side.

Fix a straight list of an ancestor. Mark its sites within coordinate
distance two of its ends, any corner of either frame, or either
transverse supporting line of the new frame. Here distance between
sites is the maximum of the two axial coordinate differences.
Only a bounded number of sites are marked, so only a bounded
number of disjoint runs on the list can meet them.

Consider a run avoiding the marks. If it misses the new frame,
it lies entirely on one strict side, since consecutive sites
cannot jump across the frame. Every test using the run meets
that side, even when another site of the test lies on the frame.
Otherwise the run lies on a coincident straight portion of the
two frames. Near this run the old child on the path selected
one geometric half-plane. All surviving tests off the line
extend into that half-plane. Tests wholly on the line could
have reached this child only if it was the increasing half-plane.
The same rule applies at the new cut, even if inside and outside
are exchanged. Thus all surviving tests again go to one child.

There are at most four lists per ancestor. A requested generator
with no potential test gives zero, and each exceptional run has
at most four allocations. Since $d=O(\log(H+1))$ by the mass
decrease, $4^{O(d)}$ is polynomial.
\end{proof}

\paragraph{A finite check of the coefficient rule.}
For a check independent of frame selection, start with a single
cell and repeatedly adjoin a neighbour. Translate both coordinate
minima to zero and discard duplicates, retaining shapes with
holes. This reaches every connected set by growing a spanning
tree. Use vertical priority throughout, contract the runs in
each column and ground the run of the lexicographically first
cell. Group the remaining edge factors by the gap between
consecutive columns they cross. Combine consecutive groups in
a balanced binary tree using \eqref{eq:signed-convolution},
extracting all pairs of the common column after sorting.
Finally extract the outer columns, counting a lone column once.
Summing the resulting coefficients reproduced the fixed counts
in the $B_h$ column of \cite[Table~2]{VGJ} through area eight.
The check uses prescribed cuts and stores the full coefficient
tables. It tests the sign and contraction rules independently
of the space bound.

\subsection{The weighted number of masks}

The factor $4$ per run comes from the allocation rule.
The coefficient $7/4$ below is a common upper bound obtained
from a binomial estimate for sparse masks and three choices
of a weight for denser masks.

\begin{lemma}[Masks and allocations]\label{lem:signed-masks}
For a frame of $s$ sites let $r(F)$ count the straight runs
of a mask $F$. For each $0\le k\le s$ the sum of $4^{r(F)}$
over masks $F$ of size $k$ is at most
\[
                  O(1)\exp\bigl(\tfrac74\sqrt{sk}\bigr).
\]
\end{lemma}
\begin{proof}
Use zeros for sites unavailable to the new mask. Cutting the
cyclic word into four lists costs at most four extra run starts.
For $p=k/s\le1/10$ the estimate follows from
$\binom sk4^k\le(4e/p)^k$ for $k>0$, with $k=0$ immediate.
Indeed $\sqrt p\log(4e/p)$ is increasing there and its value at
$1/10$ is less than $7/4$.
For the remaining range the cyclic sum with fugacity $z>0$ is
the trace of the $s$th power of
$\left(\begin{smallmatrix}1&4z\\1&z\end{smallmatrix}\right)$.
Each cyclic transition from zero to one gives weight $4$,
and each one gives weight $z$. Even the all-one word incurs at
most the four extra starts upon splitting. Bound the coefficient
at $k$ by the value at $z$ times $z^{-k}$ and the trace by twice
the larger eigenvalue to the power $s$. Thus, before the constant
factor for splitting, the exponent per site is bounded, up to $\log(2)/s$, by
\[
 \log\!\left((1+z+\sqrt{1+14z+z^2})/2\right)-p\log z.
\]
On $[1/10,1/5]$, $[1/5,2/5]$, $[2/5,1]$ use respectively
$z=1/10,1/5,1$. Upper bounds for these three affine functions
are $0.283+2.303p$, $0.458+1.610p$ and $1.100$.
The decimal inequalities follow by squaring for the radicals
and bounding each exponential below by its Taylor sum through
degree twelve. In detail, for $T(x)=\sum_{j=0}^{12}x^j/j!$ and the indicated
intercept $a$ and slope $b$, direct rational substitution gives
\[
  2T(a)>1+z,\quad (2T(a)-1-z)^2>1+14z+z^2,\quad T(b)\ge 1/z.
\]
At both ends of each interval the bound is below
$7\sqrt p/4$, so concavity proves the estimate throughout.
\end{proof}

\subsection{Recovering inherited requests}

Use the depth-first stack and mask ranks of
Section~\ref{sec:local-stack}. The extra records describe
the allocations in \eqref{eq:signed-convolution}. For $r$ runs
we have $r\le k\le\sqrt{sk}=O(\sqrt n)$.

Store two allocation bits per new ungrounded run and store
inherited choices only for exceptional runs, together with their
creation levels, lists and starting positions. By
Lemma~\ref{lem:inherited-routing} these records use $O(\ell^2)$
bits per level beyond the new allocations. To recover the request for a generator,
follow its creation and then its successive allocations down
the path. Forced allocations can be recovered by scanning the
original potential tests involving its run, including their
priority alternatives. Use their supports and the ancestral
frames to trace their destinations, discarding extracted factors.
A potential test need never be decided using unknown occupancies.
A requested generator with no possible owner gives zero. Membership
of a free site in the current domain is likewise determined by
the successive strict sides, and priorities on earlier frames by
their assigned lists. All these scans use counters and repeated
single-entry queries. Finish each mask query before starting
the next, retaining only its answer and the scan indices. Thus
tracing a test through several frames never stacks residual ranks. In particular one can enumerate the requested
generators and count the inversions of \eqref{eq:signed-convolution}
modulo two without retaining a permutation. This gives
$O(\sqrt n+\ell^{O(1)})$ bits per level in addition to the one
shared buffer. The geometric decay of mass bounds the total by
$O(\sqrt H)$.

\subsection{Direct leaves and the running time modulo one integer}

Once the free mass is below the fixed threshold, enumerate all
subsets of that size in the free domain. This takes polynomial
time in $H$ before testing coefficients, since the population
is bounded even if the free domain is large. It remains to
evaluate a coefficient on possibly many inherited generators.

After substitution, each active factor is still a pair of incidence
differences. Make a multigraph with a vertex for each pair in use,
including all requested pairs even if isolated, and a single ground
vertex for all substitutions by zero. A loop gives zero. Let $d$ be
the number of remaining edges and order and orient them by a fixed
rule. Let $I$ and $J$ be the vertex lists of the requested $p$ and
$q$ generators, each in increasing order. Both lists must have
length $d$ by degree. If $D$ is the incidence matrix, the desired
coefficient is
\[
 (-1)^{\binom d2+|\{(i,j)\in I\times J:j<i\}|}
                  \det D_I\,\det D_J .
\]
Indeed, grouping all $p$ factors first in the product gives the
first sign and grouping the requested monomial gives the second.

For either square minor, every connected component must have
equally many selected rows and edges, since entries between
distinct components vanish. On a component with $v$ vertices the
incidence rank is at most $v-1$, and connectivity requires at
least $v-1$ edges. Hence a nonzero minor requires a tree with one
omitted row in each component, including the ground as the omitted
row whenever present. Conversely, in such a tree orient away from
the omitted vertex. Each edge must be matched to the row of its
child, as seen by removing leaves. This unique matching contributes
the product of the corresponding entries in the original orientation
times the sign of the edge-to-row permutation. The criterion also
handles isolated vertices and excludes parallel pairs of edges.

All component tests can be performed by rescanning the graph.
To test for a path of length at most $2^j$ between given vertices,
try all midpoint vertices and perform the two tests with bound
$2^{j-1}$ in succession. At $j=0$ test equality or adjacency.
There are polynomially many vertices, so $j=O(\ell)$ suffices.
The search takes $O(\ell^2)$ counter bits and $\exp(O(\ell^2))$
adjacency queries. Enumerate components by testing whether a
vertex is the least in its component. Count the edges and omitted
rows of that component by further reachability queries. Deleting
a single edge in the same procedure identifies its child endpoint
as the one disconnected from the omitted vertex. Thus both
permutation signs can be obtained by counting inversions. Each
adjacency query can reconstruct the relevant factors by scans of
the stack, so the entire leaf costs $\exp(\ell^{O(1)})$ time
and $\ell^{O(1)}$ extra bits beyond the unranking buffer.

\paragraph{Time along one path.}
Fix the proposed geometry and masses at a
node. All mask and new generator allocations together cost at most
$O(1)\exp(7\sqrt{sk}/4)$ by Lemma~\ref{lem:signed-masks}.
The remaining choices and local scans cost a factor
$\exp(\ell^{O(1)})$. Bound the two recursive calls by twice the
maximum child cost. Thus it suffices to maximize the sum of the
charges $7\sqrt{sk}/4$ on a single path, up to an additive
$\ell^{O(1)}$ in the logarithm of time. By
Lemma~\ref{lem:signed-balance} each charge is at most
$(C+o(1))(\sqrt n-\sqrt m)$, and the next free mass is at most
$m$. These differences telescope as an upper bound. For any
$\epsilon>0$ the charge above a sufficiently large fixed mass is
at most $(C+\epsilon)(\sqrt n-\sqrt m)$, and the remaining
bounded tail contributes $O_\epsilon(1)$. The bound for one
modular evaluation is therefore
$\exp((C+o(1))\sqrt H)$. Summing over the possible roots, taking
the rectangle differences and looping over $h\le H$ add only
polynomial factors.

\begin{proof}[Proof of Theorem~\ref{thm:signed-stream}]
Equation~\eqref{eq:signed-tree-indicator} and the recursion give
the three rectangle residues in Lemma~\ref{thm:box}. Form their
difference modulo the same modulus. A traversal of a rooted
spanning tree visits all cells in $2(h-1)$ steps, and the directions
determine the translated set. Thus $B_h\le6^{2(h-1)}<2^{6H}$.
Apply Lemma~\ref{lem:residue-output} to each difference. Only the
final nonnegative counts need this magnitude bound. The extra time
factor is $\exp(o(\sqrt H))$ and the extra space $o(\sqrt H)$.
Finally $\log(7/5)>1/3$ by the series for
$2\operatorname{arctanh}(1/6)$, which gives $C<22$.
\end{proof}

\section{Conclusions and open questions}\label{sec:conclusions}

Both parts control the multiplicity of a decomposition. For growth
bounds we can afford many possible cuts if the two pieces give
enough information to recover one. For exact enumeration we make
the cut unique and pay for describing it. The first method leaves
two questions about the normalized sum.

\paragraph{Can the cumulative exponent vanish?}
Write
\[
 \beta_*=\limsup_{N\to\infty}\frac{\log V_N}{\log N}.
\]
Theorem~\ref{thm:cubic-abel} gives $0\le\beta_*\le177/406$.
Conjecture~\ref{conj:target} predicts $V_N\sim A\log N$, hence
$\beta_*=0$. More generally, if $u_n=n^{-\theta+o(1)}$, then
\[
 \beta_*=\max\{0,1-\theta\}.
\]
Indeed, for each $\epsilon>0$ the terms eventually lie between
$n^{-\theta-\epsilon}$ and $n^{-\theta+\epsilon}$. Sum the upper
bound through $N$ and the lower bound over $N/2<n\le N$, use
$V_N\ge1$, and let $\epsilon$ decrease to zero.
Thus a positive $\beta_*$ would disprove the conjecture, even
without assuming a power law.

The integral budget alone rules out reaching this conjecture by
optimizing the profile. Let $\gamma_{\rm cub}$ be the supremum of
the exponents allowed by Proposition~\ref{prop:joint-cuts} for
profiles of the form in Lemma~\ref{lem:cubic-profile}, varying
the cubic coefficients and normalizing at $1$.

\begin{proposition}[Limit of the two charges]\label{prop:charge-limit}
For any measurable $\phi:(0,\infty)\to(0,1)$ with
$\phi(t)+\phi(1/t)=1$ and any $0<\gamma<1$,
\[
 \int_0^\infty(\phi(t)^{-\gamma}-1)\,dt
 \ge \gamma\,\mathrm B(b,b),\qquad b=(1-\gamma)/2 .
\]
In particular $26/203\le\gamma_{\rm cub}<5/38$.
\end{proposition}
\begin{proof}
Pair reciprocal arguments. For $t\ge1$ the integrand becomes
\[
 u^{-\gamma}-1+t^{-2}\bigl((1-u)^{-\gamma}-1\bigr),
 \qquad u=\phi(t).
\]
Its second derivative is positive, and its derivative vanishes
at $u=t^q/(1+t^q)$ with $q=2/(1+\gamma)$. This minimizer is
complementary. Its cost, by integration by parts and $y=t^q$, is
\[
 \int_0^\infty\bigl((1+t^{-q})^\gamma-1\bigr)\,dt
 =\gamma\int_0^\infty y^{b-1}(1+y)^{-2b}\,dy .
\]
The boundary terms vanish since $q>1$ and $q\gamma<1$.
At $\gamma=5/38$ we have $b=33/76$. Reflect the beta integral
on $[0,1]$ about $1/2$ and use the first twenty positive terms
of the expansion of $(1-x)^{b-1}$. This gives
\[
 \gamma\,\mathrm B(b,b)>
 2\gamma(.740095)\sum_{j=0}^{19}\frac1{b+j}
             \prod_{i=1}^j\frac{i-b}{2i}>.500007 ,
\]
using $.740095^{76}<2^{-33}$. Both comparisons are rational.
The lower bound is continuous and nondecreasing in $\gamma$,
the latter because every competing cost increases. Thus even
a neighbourhood below $5/38$ violates \eqref{eq:walk-abel}.
Lemma~\ref{lem:cubic-profile} supplies the other endpoint.
\end{proof}

The exact cubic supremum is unknown. Even without the cubic
restriction the exponent $(1-\gamma)/2$ furnished by these two
charges stays above $33/76$. This puts no lower bound on
$\beta_*$ itself.

\paragraph{Does the normalized sum diverge?}
Even $\beta_*=0$ would allow a finite sum. By
\eqref{eq:critical-mass}, divergence is equivalent to $I(R)=1$.
Proposition~\ref{thm:mesoscopic-criterion} gives one sufficient
estimate on the cost of splitting a shape. The scalar example
in Section~\ref{sec:gap} shows why the present power loss leaves
this question open.

Together, divergence and $\beta_*=0$ would force $\theta=1$
whenever the exponent exists, since $\theta>1$ gives a convergent
series. They would still leave the amplitude undetermined.
For example, if $I(R)=1$ and the factor weights satisfy
$q_n\sim c/(n\log^2 n)$ with $c>0$, then
$r_n=\sum_{j>n}q_j\sim c/\log n$. The renewal is recurrent,
has span one since $q_1>0$, and $nq_n$ is slowly varying.
The strong renewal estimate following
\cite[Theorem~1.1]{AB} therefore gives
\[
 u_n\sim \frac{q_n}{r_n^2}\sim\frac{1}{cn}.
\]
Establishing such control of individual factor weights remains open.

\paragraph{How much does a separator cost?}
Theorem~\ref{thm:signed-stream} bounds the logarithm of the running
time by summing the costs of successive frames. Its constant
combines a geometric bound on $\sqrt{sk}$ with the cost of
allocating algebraic terms along occupied runs. Can one choose
a frame using both the number of occupied sites and their
arrangement into runs, while preserving a unique certificate for
each placement? A smaller constant would improve the time bound.
Whether the full area count admits $\exp(o(\sqrt H))$ time
is a separate question.

\paragraph{The growth conjecture.}
For $A>0$ the implications for the original counting problem are
\[
 B_n\sim A\kappa^n/n
 \quad\Longrightarrow\quad V_N\sim A\log N
 \quad\Longrightarrow\quad
 \begin{cases}
 \beta_*=0,\\
 I(R)=1 .
 \end{cases}
\]
The first implication follows by summation and the second by
\eqref{eq:critical-mass} and the definition of $\beta_*$. Both
conclusions on the right remain open for benzenoids.

\appendix
\section{Verification of the cubic profile}\label{app:cubic-checks}

We prove Lemma~\ref{lem:cubic-profile}. The main difficulty is the
sign of the Abel inverse in \eqref{eq:walk-abel}. A decreasing
$\Psi$ would suffice, but $\Psi$ initially increases. Five weighted
moments on $[1,\infty)$ will compensate for this increase.
All decimals in the calculation denote rational numbers.

\subsection{Slope estimates and Abel inversion}

\begin{proof}[Proof of Lemma~\ref{lem:cubic-profile}]
Both formulas give $\phi(1)=1/2$ and the same first derivative at
one. We have $\phi(t)+\phi(1/t)=1$ and $0<\phi(t)<1$.
With $w(t)=\sqrt t(t+1/4)$ put $\Psi(s)=w(1/s)K(1/s)$. Then
\[
 K(t)=\frac{cf(1/t)}{w(t)}\quad(t\ge1),\qquad
 \Psi(s)=cf(s)\quad(0<s\le1).
\]
On $[1,\infty)$ the kernel is decreasing and log-convex by
closure under sums and products of positive log-convex functions.

\smallskip\noindent\emph{Slopes on the small side.}
Write $S=t\phi'/\phi$. For $0<t\le1$ let
\[
 D_f=\frac{tf'}{f},\qquad Y=\frac{ty'}y=\frac32+D_f-\frac{t}{4+t},
 \qquad \Phi=\phi^\gamma .
\]
The derivative of $D_f$ with respect to $\log t$ is the variance of
the degrees $0,1,2,3$ weighted by the four terms of $f$. Thus $D_f$
increases. In particular $0<Y\le3/2+d+2e+3h=1.823$, so $y$ and
$\phi$ increase, the latter on the whole ray by complementarity.
Set
\[
 A(y)=\frac{(1+y)((1+y)^\nu-1)}{\nu y},\qquad
 M=\frac{yA'(y)}{A(y)}=\frac{\nu y/\phi-1}{1+y}.
\]
Here $A(0)=1$ by continuity, and $A$ increases by convexity of
$(1+y)^\nu$ and the secant slope from zero. Differentiation gives
\[
 S=\frac{Y}{A(y)},\qquad E=-\frac{tK'}K=\frac{\gamma S}{1-\Phi},
 \qquad J=1-\frac{tS'}{S}=1-\frac{tY'}Y+YM .
\]
Consequently $t(\log E)'=1-J+E\Phi$, and for $s=1/t$ we have
\[
 (\log K)''=\frac{E(J-E\Phi)}{t^2},\qquad
 \Psi'(s)=t w(t)K(t)(E-D_w),\qquad D_w=\frac{tw'}w=\frac12+\frac{t}{t+1/4}.
\]

The rational bounds in Section~\ref{sec:profile-bounds} give
\begin{equation}\label{eq:cubic-slopes}
 (1+t)S\ge1,\qquad S\le8/5,\qquad E\Phi\le J\qquad(0<t\le1).
\end{equation}
They also give $\Psi(s)\ge \Psi(1)$ for $1\le s\le1.3$ and
\begin{equation}\label{eq:cubic-caps}
 \Psi'(s)\le
 \begin{cases}
 m=.03149,&1\le s<1.1,\\
 .017,&1.1\le s<1.3,\\
 0,&s\ge1.3 .
 \end{cases}
\end{equation}
Thus $K$ is decreasing and log-convex across the entire ray, since
its first derivatives agree at one. For $t\ge1$ differentiate the
large-side formula for $\phi$ to get
\[
 S(t)=\nu Y(1/t)\frac{y(1/t)}{1+y(1/t)}
 \le1.823\nu cf(1)t^{-3/2}<1.7/t .
\]
Together with \eqref{eq:cubic-slopes} this proves
$S(t)\le(7/2)/(1+t)$ throughout.

\smallskip\noindent\emph{Five moments.}
Below one, $\phi(t)\ge y/(1+y)\ge t^{3/2}/16$ since
$c>.097$ and $y(t)\le y(1)<.1$. Thus
$K(t)\le2t^{-1/4}$, and $\Psi$ tends to zero at infinity.
Put $I_j=\int_0^1t^jK(t)\,dt$. Integration by parts followed by
$t=1/s$ gives
\[
 b_j=\int_1^\infty -\Psi'(s)s^{-j-1/2}\,ds
 =cf(1)-(j+1/2)(I_{j+1}+I_j/4).
\]
The chord estimates in Section~\ref{sec:profile-bounds} now give
$\lambda<.499964$ and the componentwise lower bounds
\begin{equation}\label{eq:cubic-moments}
 10^6(b_0,b_1,b_2,b_3,b_4)\ \ge\
 (31062,6488,951,-914,-1631).
\end{equation}

\smallskip\noindent\emph{Sign of the inverse.}
For $x>0$ define
\[
 F(x)=\int_x^\infty\frac{-\Psi'(s)}{\sqrt{s-x}}\,ds .
\]
First take $0<x<1$ and put $z=\sqrt{1-x}$. On $[1,\infty)$
subtract the weight $s^{-1/2}$, whose contribution is $b_0$.
The difference
$L_x(s)=(s-x)^{-1/2}-s^{-1/2}$ has integral $2(1-z)$ there.
Writing $-\Psi'=(m-\Psi')-m$ on the difference and on $[x,1]$ gives
\[
 F(x)=b_0-2m+\int_x^1\frac{m-\Psi'(s)}{\sqrt{s-x}}\,ds
                 +\int_1^\infty (m-\Psi'(s))L_x(s)\,ds .
\]
On $[x,1]$ we have $cf'(1)<m$ and
\[
 m-\Psi'(s)\ge c\big((2e+6h)(1-s)-3h(1-s)^2\big).
\]
On $[1,\infty)$ the factor $m-\Psi'$ is nonnegative by
\eqref{eq:cubic-caps}, so we may retain just the first four terms
of the positive expansion of $L_x$ in powers of $x/s$. Hence
\begin{equation}\label{eq:cubic-polynomial}
\begin{aligned}
 F(x)&\ge b_0-2m+c(8e/3+8h)z^3-\tfrac{16}5chz^5\\
 &\quad+\sum_{j=1}^4\frac{\binom{2j}{j}}{4^j}(1-z^2)^j
             \left(b_j+\frac{m}{j-1/2}\right).
\end{aligned}
\end{equation}
Indeed integration of $(1-s)^k/\sqrt{s-x}$ from $x$ to one
gives $4z^3/3$ and $16z^5/15$ for $k=1,2$. By the Bernstein
coefficient check in Section~\ref{sec:profile-bounds}, the lower
bound in \eqref{eq:cubic-polynomial} exceeds $.000093$ on $[0,1]$.

For $1\le x\le1.3$ we need a lower bound for the contribution
from $s\ge1.3$. Integration by parts with $\Psi(s)-\Psi(1)\ge0$ on
$[1,1.3]$ gives
$\int_1^{1.3}-\Psi'(s)s^{-1/2}\,ds\le0$. Since $-\Psi'\ge0$ thereafter
and $(s-x)^{-1/2}\ge s^{-1/2}$, that contribution is at least
$b_0$. By \eqref{eq:cubic-caps} the possible loss from $[x,1.3]$
is at most
\[
 2\big((m-.017)\sqrt{.1}+.017\sqrt{.3}\big)
 \le2\big((m-.017)\cdot.317+.017\cdot.548\big)<.031062 .
\]
This proves $F(x)>0$ in this range. For $x>1.3$, the sign
$F(x)\ge0$ follows directly from \eqref{eq:cubic-caps}.

Finally let $\mu(dr)=F(r)\,dr/\pi$. The function $\Psi$ has finite
variation on $[x,\infty)$ for every $x>0$, since it is continuously
differentiable and eventually monotone. Thus the following
interchange is absolutely convergent by the inner integral
$\int_x^s[(r-x)(s-r)]^{-1/2}\,dr=\pi$.
\[
 \int_{r>x}\frac{\mu(dr)}{\sqrt{r-x}}
 =\frac1\pi\int_x^\infty -\Psi'(s)
       \int_x^s\frac{dr}{\sqrt{(r-x)(s-r)}}\,ds
 =\Psi(x).
\]
This proves the required representation by a positive measure.
\end{proof}

\subsection{Rational bounds used in the proof}\label{sec:profile-bounds}

We give the finite checks in the order in which the estimates are
needed. Each uses only integer comparisons and rational arithmetic.

\paragraph{Rounding rule.}
The endpoints $c_-=.09743644173198$ and $c_+=.09743644173199$
enclose $c$, since
\[
 (1+4c_-f(1)/5)^{203}<2^{26}<(1+4c_+f(1)/5)^{203}.
\]
In particular $c_+ f'(1)<.03149$ and $1.823\nu c_+f(1)<1.7$.
For $x\ge0$ rational and positive integers $p,n$, take the integer
$k$ satisfying
\[
 k^n\le10^{22n}x^p<(k+1)^n,\qquad k\ge0.
\]
Use $k\,10^{-22}$ and $(k+1)10^{-22}$ as the lower and upper
bounds on $x^{p/n}$. In evaluating $y(t)$ use $t\sqrt t$ with
the square root rounded outwards and the corresponding endpoints
for $c$. For $t\le1$, bound $\phi(t)$ by subtracting the rounded powers
$(1/(1+y))^\nu$ from one, reversing the rounding direction.
At zero use $\phi(0)=0$ exactly. Round $\Phi=\phi^\gamma$ outwards
from the resulting endpoints.

\paragraph{Uniform derivative bounds.}
Start with the closed interval $[0,1]$. For a cell $[l,r]$ take
$y_-,\phi_-,\Phi_-$ at $l$ with lower rounding and $y_+,\phi_+,\Phi_+$ at
$r$ with upper rounding. Monotonicity makes these bounds valid
throughout the cell. Since $D_f$ and $t/(4+t)$ increase, we have
\[
 a=\frac32+D_f(l)-\frac r{4+r}\le Y\le
 b=\frac32+D_f(r)-\frac l{4+l}.
\]
By the monotonicity of $A$ and $1/A(y)=\nu y(1-\phi)/((1+y)\phi)$, use
\[
 S_-=\frac{a \nu y_+(1-\phi_+)}{(1+y_+)\phi_+},\qquad
 S_+=\frac{b \nu y_-(1-\phi_-)}{(1+y_-)\phi_-},\qquad
 E_\pm=\frac{\gamma S_\pm}{1-\Phi_\pm},
\]
where $S_+=b$ if $l=0$. These enclose $S$ and $E$. Use
\[
 \begin{aligned}
 tY'&\le U=\frac{dr+4er^2+9hr^3}{f(l)}-D_f(l)^2-\frac{4l}{(4+l)^2},\\
 M&\ge M_-=\max\left(0,\frac{\nu y_-/\phi_+-1}{1+y_-}\right),\\
 J&\ge J_-=1-\max(U/a,U/b)+aM_- .
 \end{aligned}
\]
The first bound uses $tD_f'=(dt+4et^2+9ht^3)/f(t)-D_f^2$.
The second follows from $A'\ge0$ and the increase of
$(\nu y/\phi-1)/(1+y)$ with $y$ at fixed $\phi$.

For \eqref{eq:cubic-slopes} require $(1+l)S_-\ge1$,
$S_+\le8/5$ and $E_+\Phi_+\le J_-$. Put $v=E_+-D_w(l)$.
If $v\le0$, then $\Psi'\le0$ on the corresponding range of $s$.
Otherwise require $l>10/13$ and test
\[
 r\,w(r)(\Phi_-^{-1}-1)v\ \le\
 \begin{cases}
 .017,&l\le10/11,\\
 .03149,&l>10/11 .
 \end{cases}
\]
Use the upper square root in $w(r)$. This proves
\eqref{eq:cubic-caps}, including cells that cross a threshold.
On every cell with $r\ge10/13$ also require
\[
 E_-\ge D_w(r)\qquad\text{or}\qquad
 w(l)(\Phi_+^{-1}-1)\ge c_+f(1)
\]
with the lower square root in $w(l)$. In the first case $\Psi$ is
nondecreasing in $s$, and in the second it is at least $\Psi(1)$.
Starting at $s=1$ proves $\Psi(s)\ge \Psi(1)$ through $s=1.3$.

Bisect each failing cell and require success by depth $24$.
Starting from $[0,1]$ gives $56$ terminal cells.

\paragraph{Integral and moments.}
The derivative checks prove convexity of $K$. Put
$t_i=(i/300)^4$ for $0\le i\le300$.
Use $K(t)\le2t^{-1/4}$ through $t_1$, charging
$8/(3\cdot300^3)$ to each $I_j$ for $0\le j\le5$.
For $i\ge1$ let $k_i=\Phi_-(t_i)^{-1}-1$ using the lower endpoint
evaluation above. On each $[l,r]=[t_i,t_{i+1}]$, $1\le i<300$,
put $v=(k_{i+1}-k_i)/(r-l)$. The upper chord contributes
\[
 (k_i-lv)\frac{r^{j+1}-l^{j+1}}{j+1}
       +v\frac{r^{j+2}-l^{j+2}}{j+2}
\]
to the bound on $I_j$. For the tail use $t=x^{-2}$ to obtain
\[
 \begin{aligned}
 \int_1^\infty K(t)\,dt&=2c\int_0^1\frac{f(x^2)}{1+x^2/4}\,dx\\
 &\le 2c_+\sum_{i=0}^{10}\left(-\frac14\right)^i
 \left(\frac1{2i+1}+\frac d{2i+3}+\frac e{2i+5}+\frac h{2i+7}\right).
 \end{aligned}
\]
The geometric sum ends at an even index, hence bounds the
reciprocal from above. The strict upper bounds in millionths are
\[
\begin{array}{c|rrrrrrrr}
 & I_0&I_1&I_2&I_3&I_4&I_5&\text{tail}&\lambda\\\hline
 &311046&92208&49987&33542&25032&19893&188918&499964 .
\end{array}
\]
Use the unrounded sums with $c_-$ in
$cf(1)-(j+1/2)(I_{j+1}+I_j/4)$ and round down to millionths
to obtain \eqref{eq:cubic-moments}.

\paragraph{Bernstein coefficients.}
In the right side of \eqref{eq:cubic-polynomial} insert the
lower bounds \eqref{eq:cubic-moments}, $c_-$ for the coefficient
of $z^3$ and $c_+$ in the negative term of degree five. Expand
$(1-z^2)^j$ by the binomial theorem and write the resulting
lower polynomial as $\sum_{k=0}^8 p_k z^k$. The $33$ rational
comparisons are
\[
 \sum_{k=0}^{\min(8,i)}p_k\frac{\binom ik}{\binom{32}k}
 >.000093\qquad(0\le i\le32).
\]
Multiplying by $\binom{32}i z^i(1-z)^{32-i}$ and summing
recovers the polynomial on the left and the constant on the right
by the binomial theorem. Hence the lower bound holds on $[0,1]$.

\section*{Declarations}
\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Fable (Claude Code)
and Astra \mbox{(OpenAI Codex)} to assist with exploration,
manuscript revision and verification code. After using these tools, the
author reviewed and edited the content as needed and takes full
responsibility for the content of the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The three verification programs are in \texttt{anc/scripts/} in the
arXiv source archive and in \texttt{verification.tar.gz} in the
Zenodo package. They reproduce the rational bounds in
Appendix~\ref{app:cubic-checks}, the short-walk counts in
Section~\ref{sec:perimeter-enumeration} and the comparison with
the fixed counts of \cite[Table~2]{VGJ} in
Section~\ref{sec:signed-stream}. Each program includes its numerical
inputs and uses only the Python standard library.

\end{document}